\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[margin=30mm,headheight=15pt]{geometry}
\usepackage{parskip,longtable,booktabs,array,calc,fancyhdr,xcolor}
\usepackage[unicode,colorlinks]{hyperref}
\usepackage[depth=2]{bookmark}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-3.25ex \@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}%
  {\normalfont\large\bfseries\raggedright}}
\makeatother
\definecolor{ink}{HTML}{18344A}
\definecolor{teal}{HTML}{126568}
\hypersetup{pdftitle={Arithmetic from Relative Quantities and Iteration},
 pdfsubject={A survey of arithmetic recovery from relative quantities and iteration},
 pdfkeywords={First-order definability, difference measurement, regular variation, Abel equation, tetration, locality, o-minimality},
 pdfauthor={Etsuo Kato},linkcolor=ink,citecolor=teal,urlcolor=teal}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{\color{ink}\bfseries Arithmetic from Relative Quantities\\and Iteration}
\author{Etsuo Kato\\[2pt]\small\href{https://orcid.org/0009-0009-4172-0817}{ORCID 0009-0009-4172-0817}}
\date{\small 2 January 2027}
\begin{document}
\maketitle
\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
\noindent
A division table determines a group operation. Equality of entries retains the group with its origin forgotten. For nonlinear tables one can recover a copy of positive arithmetic on the original set while its usual addition remains undefinable even with parameters. We compare three families with identical limiting laws, study changes of scale preserving two Abel difference relations, and explain why separately named Kneser tetrations fail to define successor. Allowing the base to vary in a single ternary relation changes the answer. We prove that density of the available bases on some final interval suffices for uniform parameter-free recovery of positive arithmetic. An inverse function in the recovered copy determines the missing numerical scale. For every such base set, the parameter-free definable relations on positive tuples are exactly those of the real field with predicates for the integers and the available bases. With parameters they are precisely the projective sets if and only if the base set is projective. Finally, two distinct normalized real analytic tetrations with bases above \(e^{1/e}\) define multiplication and the integers over addition. Their transition on positive times alone retains the integers over ordered addition but loses global multiplication. The transition structure is locally o-minimal exactly when the bases coincide.

\textbf{Keywords.} First-order definability, difference measurement, regular variation, Abel equation, tetration, locality, o-minimality.

\textbf{MSC 2020.} 03C64, 03C40, 03E15, 39B12, 26A12, 20E05.

\end{abstract}
\clearpage
\tableofcontents
\medskip

\section{1. What is to be recovered?}\label{what-is-to-be-recovered}

Suppose an instrument returns the ratio of two positive readings. A second instrument returns only a yes or no answer to the question whether two pairs of readings have the same ratio. A third returns the ratio as a mark on a separate scale. Which of these instruments can locate the point representing one on the input scale? The numerical formula for the ratio is the same in all three descriptions. What varies is the set of experiments that can be performed with the answer.

The issue becomes sharper for iteration. If an instrument returns the position at time \(t\) and the scale on which it reports positions also accepts times, a position can be submitted as a time. If the instrument has a control for the base, one can ask for the existence of a setting solving an equation. A collection of instruments, one for each fixed setting, need not support this last experiment in a finite formula.

We study these distinctions in the ordinary real structures themselves. Throughout, \(D=(0,\infty)\), \(U=(1,\infty)\) and \(\mathbb N_0=\{0,1,\ldots\}\). The graph of an operation is its full input-output relation, including the restriction on the inputs. Equality is always available. Unless stated otherwise, definitions are first-order and parameter-free. A displayed real formula used to verify a definition may involve functions unavailable in the language. We indicate how to separate that calculation from the definition.

\subsection{1.1 Four standards of recovery}\label{four-standards-of-recovery}

Let \(M\) be an observation structure on a set \(X\) and let \(R\) be the intended relation on \(X^k\). There are several distinct questions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Invariance.} Must every automorphism of \(M\) preserve \(R\)? For a family of observations we can also ask whether isomorphisms between different members preserve the intended relations.
\item
  \textbf{Interpretation.} Can definable sets and relations, possibly modulo a definable equivalence relation, present a structure isomorphic to the intended one?
\item
  \textbf{Recovery on the given set.} Is there a formula \(\varphi\) with \(\varphi(M)=R\) on the given labels?
\item
  \textbf{Uniform recovery.} Does the same formula work in every member of a specified family? If auxiliary parameters are allowed, their number and positions must be fixed in advance.
\end{enumerate}

An affirmative answer to the third question implies invariance by induction on formulas. With parameters one uses the pointwise stabilizer of those parameters. \hyperref[which-addition-has-been-found]{Section~5} gives rigid structures failing the third test and a family passing that test member by member while failing the fourth. In particular, replacing the search for a definition by the computation of a symmetry group can discard the main difficulty.

Here is a useful general observation. If \(f:M\to N\) is an isomorphism, then for each formula with parameters \(\bar a\),
\[
 f[\varphi(M,\bar a)]=\varphi(N,f\bar a),
\]
with \(f\) acting coordinatewise on tuples. Atomic formulas give the assertion by definition. Bijection commutes with Boolean operations and with projection, which proves the induction. We will use the statement also when the two structures have the same underlying set. In that case one must still apply \(f\) to the intended graph.

\subsection{1.2 Route through the survey}\label{route-through-the-survey}

\hyperref[division-coincidences-and-a-forgotten-origin]{Sections~2} and \hyperref[the-positive-line-as-a-test-of-the-language]{3} give the elementary algebra and logic. \hyperref[ratio-tables-with-a-common-domain]{Sections~4}--\hyperref[oscillation-as-a-source-of-arithmetic]{6} examine continuous ratio tables. \hyperref[elapsed-time-and-the-freedom-of-an-abel-coordinate]{Sections~7} and \hyperref[two-exponential-clocks-determine-a-scale]{8} treat equality of elapsed times and simultaneous rigidity. \hyperref[named-graphs-and-bounded-neighborhoods]{Sections~9} and \hyperref[a-group-obstruction-to-successor]{10} explain why named graphs give a strong negative result. \hyperref[recovering-order-and-a-copy-of-arithmetic-from-varying-bases]{Sections~11} and \hyperref[recovering-the-numerical-reference-without-the-base-endpoint]{12} reconstruct arithmetic from varying bases and identify the precise use of a reference point. \hyperref[detecting-integers-after-arithmetic-recovery]{Sections~13} and \hyperref[small-differences-and-a-change-of-language]{14} compare integer detection and the behavior of transitions. \hyperref[scope-dependencies-and-further-problems]{Section~15} collects questions and the dependencies of the arguments.

The overview \cite{S} treats reconstruction across several areas, including statistical identification. The present survey follows one question across changes of language. The ratio tables and rigidity arguments draw on \cite{22,25}. The comparison between named graphs, varying bases and transitions draws on \cite{1,5,8,23,24,30}. The proofs below are expository derivations of the indicated results. In particular the two-scale calculation belongs to classical regular variation. \hyperref[res:12.3]{\mbox{Theorem~12.3}} partially answers the question in \cite[Section~8]{23} about restrictions on the base variable that preserve arithmetic. It extends the full-interval construction using the analytic estimates of \cite{1}. We make no claim of priority.

\subsection{1.3 Notation and domains}\label{notation-and-domains}

\begingroup\small\renewcommand{\arraystretch}{1.22}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.18}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.82}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Sections
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Symbols and their roles
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Throughout & \(D\) consists of the positive labels and \(U\) of the labels greater than one. \\
2--3 & \(D_G\) is right division and \(C\) compares two divisions. \\
4--6 & \(h\) is the profile, \(H_a\) its normalization, \(J_a\) its inverse after normalization, and \(J=g^{-1}\) in logarithmic input coordinates. \(L(x,y)\) is a limit of binary laws. \\
7--8 & \(A_b,A_c\) and \(B_\beta,B_\gamma\) are source and target heights. \(Y_1,Y_2\) are target heights pulled back by the point map. \\
9--13 & \(B\) indexes accessible bases. \(\mathcal N_B\) names separate graphs and \(\mathcal V_B\) quantifies the base. \(B_*=(\eta,\infty)\) is the full set of bases. \\
11--12 & \(d\) is a reference base, \(L=\log d\) a number, and \(M\) the arithmetic copy. The label \(d\) represents \(1_M\). \\
13 & \(\mathcal R_B=(\mathbb R,+,\cdot,\mathbb Z,B)\) names both the integers and the available bases. \\
13--14 & \(H\) denotes a time transition or a test function. In \hyperref[recovering-a-spacing-without-zeros]{Section~14.2}, \(M\) is a set of positions of maxima. \\
\end{longtable}
\endgroup

Letters used for local bounds, differences and auxiliary functions are scoped to the argument in which they are introduced.

\section{2. Division, coincidences and a forgotten origin}\label{division-coincidences-and-a-forgotten-origin}

\subsection{2.1 Right division}\label{right-division}

For a group \(G\) use the convention
\[
 D_G(x,y)=xy^{-1}.
\]

The order of the letters will matter. Right division as a primitive operation belongs to the theory of Ward quasigroups \cite{JV}. In particular
\[
 D_G(D_G(x,z),D_G(y,z))=D_G(x,y).
\]

The following familiar facts explain what survives when the group language is reduced to this operation.

\phantomsection\label{res:2.1}\textbf{Proposition~2.1 (closure and quotients).} A nonempty subset of \(G\) is a subgroup precisely when it is closed under \(D_G\). Equivalence relations compatible with \(D_G\) in both arguments are in bijection with normal subgroups.

\textbf{Proof.} If \(a\) belongs to the subset, \(D_G(a,a)\) supplies \(e\). The terms \(D_G(e,x)\) and \(D_G(x,D_G(e,y))\) supply inverse and product. The converse follows by closure under those operations. The empty set satisfies the universal closure condition but has no identity.

A compatible equivalence respects these same constructions. For \(N=[e]\), equivalence of \(n\) and \(e\) implies equivalence of \(gng^{-1}\) and \(e\). Moreover
\[
 x\sim y\quad\Longleftrightarrow\quad xy^{-1}\in N
\]
by dividing on the right by \(y\) and multiplying back. Conversely, the fibers of \(G\to G/N\) are compatible because a homomorphism preserves right division. These procedures are inverse.~\(\square\)

If the observed data are the graph of \(D_G\), compatibility here means that the operation descends to classes. It does not require the truth value of the ternary graph predicate to be unchanged under arbitrary independent replacement of its output by an equivalent element. Such a requirement would force singleton classes, since every element occurs as a unique output.

\subsection{2.2 Equality of divisions}\label{equality-of-divisions}

Write \(C(x,y,z,w)\) for \(D_G(x,y)=D_G(z,w)\). The relation determines the ternary operation
\[
 [x,y,z]=xy^{-1}z,\qquad C([x,y,z],z,x,y).
\]

Conversely \(C(x,y,z,w)\) says \([x,y,w]=z\). This is the heap associated with the group \cite{Ce}. Its laws include
\[
 [x,y,y]=x=[y,y,x],\qquad
 [[x,y,z],u,v]=[x,y,[z,u,v]].
\]

Both follow by cancellation and associativity. Choosing a point \(o\) gives the group operation \(x*_o z=[x,o,z]\), with identity \(o\) and inverse \([o,x,o]\). The map \(x\mapsto xo^{-1}\) identifies it with the original group.

\phantomsection\label{res:2.2}\textbf{Proposition~2.2 (all changes of labels).} A bijection \(f:G\to G'\) preserves the coincidence relation in the forward direction exactly when \(f(x)=\theta(x)a\) for a group isomorphism \(\theta:G\to G'\) and \(a\in G'\).

\textbf{Proof.} Forward preservation and uniqueness of the solution in the first slot give \(f([x,y,z])=[f(x),f(y),f(z)]\). Put \(a=f(e)\). Then
\[
 f(xz)=f(x)a^{-1}f(z),
\]
so \(\theta(x)=f(x)a^{-1}\) is a bijective homomorphism. Conversely the common right factor cancels in every quotient and \(\theta\) preserves equality.~\(\square\)

All right translations preserve coincidences, independently of the group automorphisms of \(G\). For \(|G|>1\) they act transitively, so no point is definable without parameters. The argument also explains why naming one point works for coincidences while identifying a unit can be harder when the inputs and outputs are separated.

\subsection{2.3 Convexity and the ambient group}\label{convexity-and-the-ambient-group}

On \(D\) under multiplication a convex identity class containing \(a\ne1\) contains some \(b>1\) by inversion. It contains every \(b^n\), \(n\in\mathbb Z\), and therefore every interval \([b^n,b^{n+1}]\). These intervals cover \(D\). Thus a group congruence with convex classes is equality or the universal equivalence. The identical argument with \(nb\) works for \((\mathbb R,+)\) and \(b>0\).

Without convexity the assertion fails. For example, \(2^{\mathbb Z}\) gives a nontrivial proper subgroup and the quotient records logarithmic phase modulo \(\log 2\). Without the ambient group the proof also fails. The range of an Abel coordinate can be a right ray. Translating every value to the right stays in the ray, but the inverse translation need not be defined everywhere. In \hyperref[elapsed-time-and-the-freedom-of-an-abel-coordinate]{Section~7} this difference will distinguish an embedding from an automorphism.

\section{3. The positive line as a test of the language}\label{the-positive-line-as-a-test-of-the-language}

\subsection{3.1 Three experiments}\label{three-experiments}

Let \(R(x,y,z)\) mean \(x/y=z\) on \(D\). The unique diagonal value defines \(1\), and \(R(z,y,x)\) defines \(xy=z\). The map \(x\mapsto x^c\) for \(c>0\) is an order-preserving automorphism. Since squaring moves \(2\), the graph of ordinary addition cannot be defined without parameters, even in the presence of order.

Supplying the graph \(S(u,v)\) of \(v=u+1\) changes the conclusion. In the language of \(R,S\) the formula
\[
 \exists u\,\exists v\,
 \big(R(x,y,u)\land S(u,v)\land R(z,y,v)\big)
 \tag{3.1}\label{eq:3.1}
\]
defines \(x+y=z\). Indeed, \(z/y=1+x/y\). Now \(x<y\) is equivalent to \(\exists z\in D\ (x+z=y)\). There is no named zero, so this last formula defines strict order.

With only equality of ratios one can define \(xy^{-1}z\) as in \hyperref[division-coincidences-and-a-forgotten-origin]{Section~2}. A rescaling of every label moves the intended unit. With two disjoint sorts, an input sort and an answer sort, a common rescaling of the input labels can even fix every answer. A formula such as \hyperref[eq:3.1]{(3.1)} must therefore specify the sort of its quantified variables.

\subsection{3.2 A negative result with arbitrary parameters}\label{a-negative-result-with-arbitrary-parameters}

\phantomsection\label{res:3.1}\textbf{Proposition~3.1.} Ordinary addition on \(D\) is undefinable in \((D,<,R)\) with any parameters from \(D\).

\textbf{Proof.} Use the external isomorphism \(x\mapsto\log x\) onto the ordered additive group of the reals with the corresponding parameters. In this group rational scalar multiplication is definable by clearing denominators. Every definable set is a finite Boolean combination of affine comparisons with rational linear part and constants in the rational span of the parameters.

For the last assertion, write a quantifier-free condition as a finite disjunction of conjunctions, splitting disequalities into two strict inequalities. In a conjunction isolate a variable to be eliminated. An equality with nonzero coefficient allows substitution. Otherwise retain all conditions independent of the variable and compare each lower bound with each upper bound. Require strict inequality when either bound is strict. These comparisons suffice by taking the largest lower and smallest upper bounds, using density between distinct endpoints. If either list is empty, unboundedness supplies a witness. Induction and negation eliminate all quantifiers.

The graph of a unary function has empty interior. Away from the finitely many lines of equality in a defining Boolean combination, every comparison is locally constant in truth value. Thus the graph lies in a finite union of lines, after constant comparisons are discarded. If addition were definable, adding \(1\) would give in logarithmic coordinates the function
\[
 L(u)=\log(1+e^u),\qquad L''(u)=\frac{e^u}{(1+e^u)^2}>0.
\]

Every nonvertical line meets its graph at most twice by strict convexity. A vertical line meets it once. Finitely many lines cannot cover the graph.~\(\square\)

Naming \(2\) eliminates the squaring automorphism and leaves the conclusion of \hyperref[res:3.1]{\mbox{Proposition~3.1}} unchanged. In fact an increasing automorphism of the multiplicative group is a power, since in logarithmic coordinates it is increasing and additive, hence linear by rational approximation. Fixing \(2\) therefore makes this ordered structure rigid. This is already a rigid example failing to define the intended arithmetic.

\subsection{3.3 A convention about limits}\label{a-convention-about-limits}

Assume order has been obtained. For a definable family \(V(a,x)\) of unique positive values and a definable set \(I\) unbounded above, the assertion \(\lim_{a\in I,\ a\to\infty}V(a,x)=z\) abbreviates
\[
 \forall l,h\ \big(l<z<h\ \Longrightarrow\
 \exists m\ \forall a\in I\
 (a>m\ \Longrightarrow\ l<V(a,x)<h)\big).
\]

The analogous right limit at \(p\) uses \(p<a<m\) with \(m>p\). At the missing endpoint zero use \(a<m\) on \(D\). A restricted limit in several variables needs witnesses beyond every threshold. Without them the displayed condition may hold for every \(z\). A supremum likewise means an upper bound no larger than every upper bound. Existence in each application is a fact about the real numbers. None of these formulas quantifies over sequences or over functions.

This convention is useful even before any addition has been found. It allows comparison of quantities approaching the same endpoint when their numerical difference is unavailable.

\section{4. Ratio tables with a common domain}\label{ratio-tables-with-a-common-domain}

Let \(h:U\to D\) be an increasing homeomorphism. On \(D\) observe the single relation
\[
 R_h(a,b,z)\quad\Longleftrightarrow\quad
 a,b\in U,\quad h(a)=z h(b).
\]

Call the resulting structure \(M_h\). Changing \(h\) by a positive constant factor has no effect. The input set \(U\) is a proper subset of the answer set. Precisely this overlap permits a useful family of experiments \cite{25}.

\subsection{4.1 Composition and transport}\label{composition-and-transport}

The first projection defines \(U\). The formula
\[
 \exists a,b,c\,
 (R_h(a,b,x)\land R_h(b,c,y)\land R_h(a,c,z))
 \tag{4.1}\label{eq:4.1}
\]
gives \(xy=z\). The forward implication is cancellation. For the converse pick \(c\in U\) and use surjectivity twice, first at \(yh(c)\) and then at \(xh(b)\). Thus multiplication is available on all of \(D\), including arguments for which \(h\) is undefined. Its identity and division are definable, and \(x<y\) means \(y/x\in U\).

For fixed \(a\in U\) write \(H_a(b)=h(b)/h(a)\), \(J_a=H_a^{-1}\). Both are read from the same graph, by exchanging a variable input and the output. Now transport the product on \(U\) to \(D\),
\[
 P_a(x,y)=H_a(J_a(x)J_a(y)).
\]

This is an associative, commutative law, strictly increasing in each argument. It has no identity in \(D\), since \(U\) does not contain the multiplicative unit. For \(h(a)=\log a\) it is exactly addition. For a general \(h\) we ask whether a limit of these laws suffices.

The disjoint-sort variant in \cite[Proposition~16]{25} keeps \hyperref[eq:4.1]{(4.1)} but loses the test \(y/x\in U\). In fact neither order nor addition on the answer sort is then definable, even with parameters from both sorts. To see this, identify the two sorts externally with copies of \(\mathbb R\) by \(\log h\) on inputs and \(\log\) on answers. The table becomes subtraction between the copies. For finitely many parameters their coordinates span a countable rational vector space. Choose a positive real outside this span, extend it together with a basis of the span to a rational basis of \(\mathbb R\), and negate just that basis vector in both copies. The resulting automorphism fixes the parameters and reverses the comparison of the chosen vector with zero. Ordinary positive addition on answers would define their order by positive differences, so it too is excluded.

\subsection{4.2 Two scales and a full limiting law}\label{two-scales-and-a-full-limiting-law}

Set \(g(u)=h(e^u)\) for \(u>0\) and \(J=g^{-1}\). Thus \(J(s)=\log h^{-1}(s)\), whereas \(J_a(x)\) is an input label. With \(s=h(a)\),
\[
 P_a(x,y)=\frac{g(J(sx)+J(sy))}{s}.
 \tag{4.2}\label{eq:4.2}
\]

Fix one endpoint, either \(a\downarrow1\) or \(a\to\infty\). The corresponding endpoint for \(s\) and \(u=\log a\) is zero or infinity, respectively. All limits in the following theorem use this one choice.

\phantomsection\label{res:4.1}\textbf{Theorem~4.1 (two-scale test, \cite[Theorems~2 and 4]{25}).} The following assertions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Both \(d_n=\lim H_a(a^n)\), \(n=2,3\), exist in \(D\), and \(d_2>1\).
\item
  For some \(\alpha>0\), \(J(sx)/J(s)\to x^\alpha\) for every \(x>0\).
\item
  The limits \(L(x,y)=\lim P_a(x,y)\) exist in \(D\) for all \(x,y>0\) and \(L(1,1)>1\).
\end{enumerate}

When they hold,
\[
 \alpha=\frac{\log2}{\log d_2},\qquad
 d_n=n^{1/\alpha}\ (n\ge1),\qquad
 L(x,y)=(x^\alpha+y^\alpha)^{1/\alpha}.
 \tag{4.3}\label{eq:4.3}
\]

In \hyperref[eq:4.3]{(4.3)}, \(d_n\) now denotes \(\lim H_a(a^n)\) for every positive integer \(n\). This quantification over \(n\) is external. The test and the graph of \(L\) use fixed formulas.

\textbf{Proof.} Suppose first that the two limits exist. Since \(H_a(a^n)=g(nu)/g(u)\), telescoping gives a limit \(\Lambda_0(c)\) for each multiplier \(c\) in \(\Lambda=2^{\mathbb Z}3^{\mathbb Z}\). Explicitly,
\[
 \frac{g(cdu)}{g(u)}
 =\frac{g(cdu)}{g(du)}\frac{g(du)}{g(u)}.
\]

The same identity with \(d=1/c\) gives reciprocal limits. Hence \(\Lambda_0\) is multiplicative, and monotonicity of \(g\) makes it nondecreasing. For \(m=\lfloor n\log_2 3\rfloor\),
\[
 d_2^m\le d_3^n\le d_2^{m+1}.
\]

Take logarithms, divide by \(n\) and let \(n\) increase. With \(\rho=\log d_2/\log2>0\) this gives \(d_3=3^\rho\), hence \(\Lambda_0(c)=c^\rho\) throughout \(\Lambda\).

The ratio \(\log 3/\log 2\) is irrational by unique factorization. The pigeonhole principle applied to fractional parts of its integer multiples gives arbitrarily small positive elements of \(\log\Lambda\). Their integer multiples approximate any given real number from both sides. Thus \(\Lambda\) is dense in \(D\). Bracketing any \(c>0\) by elements of \(\Lambda\) now gives \(g(cu)/g(u)\to c^\rho\).

Fix \(x>0\) and choose \(0<l<x^{1/\rho}<r\). With \(u=J(s)\) one has eventually \(g(lu)<sx<g(ru)\). Inverting and shrinking the bracket gives assertion 2 with \(\alpha=1/\rho\).

From assertion 2 one recovers \(g(cu)/g(u)\to c^{1/\alpha}\) by the same inversion argument, interchanging the functions. The multiplier in \hyperref[eq:4.2]{(4.2)},
\[
 \frac{J(sx)+J(sy)}{J(s)},
\]
tends to \(x^\alpha+y^\alpha\). Bound it above and below by fixed positive numbers and use the just established ratio limits. This proves assertion 3 and the formula for \(L\).

Finally suppose only assertion 3. Write \(P^{[s]}\) for the right side of \hyperref[eq:4.2]{(4.2)}. The exact identity
\[
 P^{[s]}(rx,ry)=rP^{[rs]}(x,y)
\]
makes \(L\) homogeneous. It is nondecreasing in both entries. If the coordinates of a pair lie between those of \((x/r,y/r)\) and \((rx,ry)\), \(r>1\), its value lies between \(L(x,y)/r\) and \(rL(x,y)\). This proves continuity. Now \(J_a(1)=a\), so
\[
 H_a(a^2)=P_a(1,1),\qquad
 H_a(a^3)=P_a(P_a(1,1),1).
\]

The first limit is \(d_2=L(1,1)>1\). Bound the inner value in the second expression between \(d_2/r\) and \(rd_2\), pass to the limit at fixed arguments, then let \(r\downarrow1\). This yields \(d_3=L(d_2,1)\). All substitutions preserve either endpoint.~\(\square\)

The passage from two multipliers to a power law is a monotone case of the characterization theory in \cite[Theorem~1.10.2]{BGT}. The composition of an inverse, a sum and the original function also occurs in the tail analysis of Archimedean copulas \cite[proof of Theorem~4.1]{CS}. There the question concerns limiting dependence. Here a further issue is which operations allow the limiting expression to be written as a formula. In assertion 1, \(a^2\) and \(a^3\) are finite products. One need not have defined the numerical points \(2,3\) or quantified over exponents.

\subsection{4.3 Checking the endpoint and the normalization}\label{checking-the-endpoint-and-the-normalization}

At the lower endpoint \(J(s)\sim h^{-1}(s)-1\), by \(\log(1+v)\sim v\). At infinity these functions need not be asymptotic. For example \(h=\log\) gives \(J(s)=s\) while \(h^{-1}(s)-1=e^s-1\). The logarithm in \hyperref[eq:4.2]{(4.2)} treats both endpoints correctly.

Take \(h(a)=(a-1)^p\) with \(p>0\). At the lower endpoint \(g(u)\sim u^p\). At infinity \(g(2u)/g(u)=(e^u+1)^p\) diverges. Thus the two tests can have different outcomes. More generally one can use \(g(u)=u^p\) for \(u\le1\) and \(g(u)=u^q\) for \(u\ge1\). This is an increasing homeomorphism for any \(p,q>0\). It gives two limiting additions with indices \(1/p,1/q\) on exactly the same labels.

The strict inequality in the test is substantive. For \(g(u)=\log(1+u)\) at infinity both ratios tend to one. Here \(J(s)=e^s-1\), and \hyperref[eq:4.2]{(4.2)} becomes
\[
 \frac{\log(e^{sx}+e^{sy}-1)}s\ \longrightarrow\ \max(x,y).
\]

Indeed the argument of the logarithm is between \(e^{s\max(x,y)}\) and twice that quantity. The limiting law is idempotent. It cannot be carried to positive addition by a bijection.

\subsection{4.4 A field on an interval and arithmetic on the labels}\label{a-field-on-an-interval-and-arithmetic-on-the-labels}

The study of additive reducts \cite{MPP,Pe} and the o-minimal trichotomy \cite{PS} provide useful comparisons. A particularly close result is \cite[preprint, Fact~1.1]{HW}, which credits the argument to \cite[Section~3]{MPP}. An expansion of the ordered additive reals defining a nonaffine \(C^2\) function on an open interval defines, with parameters, an ordered field isomorphic to the real field on some interval. This implication does not require o-minimality.

For a \(C^2\) profile \(h\), transport the entire structure by the external logarithm as in \cite{25}. Formula \hyperref[eq:4.1]{(4.1)} supplies the ordered additive reals in these coordinates. Fixing the second input at \(v>0\) gives the function
\[
 u\longmapsto K(u)-K(v),\qquad K(u)=\log h(e^u),\quad u>0.
\]

It is \(C^2\) and cannot be affine since \(K(u)\to-\infty\) at zero. If a bounded open interval is required, choose one around a point where the second derivative is nonzero. The field criterion applies. It leaves open which operation on the original labels represents addition. \hyperref[res:4.1]{\mbox{Theorem~4.1}} instead tests a particular limit under mere continuity and monotonicity, keeps the given multiplication and defines the resulting law uniformly without choosing \(v\).

There is also a distinction between a field on an interval and a field on the whole ordered line. In the o-minimal setting Edmundo \cite{Ed} relates semiboundedness to the absence of a definable bijection between a bounded and an unbounded interval and to the obstruction to a compatible real closed field on the entire domain. See \cite{ES} for expansions of semibounded structures. \hyperref[which-line-carries-multiplication]{Section~14.4} exhibits a related local versus global distinction in a transition structure that itself defines \(\mathbb Z\) and hence falls outside the o-minimal hypotheses.

\section{5. Which addition has been found?}\label{which-addition-has-been-found}

Put \(\pi_\alpha(x)=x^\alpha\) and denote the law in \hyperref[eq:4.3]{(4.3)} by \(x\oplus_\alpha y\). Then
\[
 \pi_\alpha(x\oplus_\alpha y)=\pi_\alpha(x)+\pi_\alpha(y),\qquad
 \pi_\alpha(xy)=\pi_\alpha(x)\pi_\alpha(y).
\]

These identities prove an external isomorphism. Formula \hyperref[eq:3.1]{(3.1)} applied to \(S_\alpha(u)=u\oplus_\alpha1\) yields \(x\oplus_\alpha y\). At \((1,1)\) it returns \(2^{1/\alpha}\). The arithmetic on the two sides can disagree even about this first sum.

\subsection{5.1 Recovering the change of coordinate}\label{recovering-the-change-of-coordinate}

\phantomsection\label{res:5.1}\textbf{Proposition~5.1 (calibration, \cite[Proposition~5]{25}).} Once multiplication, order and \(\oplus_\alpha\) are available, ordinary addition is definable exactly when \(\pi_\alpha\) is definable, over the same parameter set. The conversion of formulas works uniformly in \(\alpha\).

\textbf{Proof.} Given the power map use
\[
 x+y=\pi_\alpha\big(\pi_\alpha^{-1}(x)\oplus_\alpha\pi_\alpha^{-1}(y)\big).
\]

Conversely use ordinary positive differences in the formula
\[
 \pi_\alpha(x)=\lim_{t\downarrow0}
 \frac{((tx)\oplus_\alpha1)-1}{(t\oplus_\alpha1)-1}.
 \tag{5.1}\label{eq:5.1}
\]

Both differences are positive. The expansion \((1+v)^{1/\alpha}=1+v/\alpha+o(v)\) at zero gives the limit after setting \(v=(tx)^\alpha\) and \(v=t^\alpha\). Only the verification uses \(\alpha\).~\(\square\)

For positive rational \(\alpha=m/n\) the equation \(z^n=x^m\) supplies the power with no parameters. This is a separate finite formula for each pair \(m,n\). It gives no formula with \(m,n\) as variables.

An isomorphism between two tables passing the same endpoint test with indices \(\alpha,\beta\) is an increasing multiplicative bijection. It must be \(x\mapsto x^\gamma\) for some \(\gamma>0\), by the argument following \hyperref[res:3.1]{\mbox{Proposition~3.1}}. Comparing the sums of the two units forces \(\gamma=\alpha/\beta\). For profiles \(h,k\), preservation of the ratio graph then amounts to
\[
 k(x^\gamma)=C h(x)^\gamma\qquad(x>1)
\]
for a constant \(C>0\), by fixing the denominator. This condition also suffices by division. In particular each individual table passing the test is rigid.

\subsection{5.2 Three profiles with the same lower index}\label{three-profiles-with-the-same-lower-index}

Fix \(p>0\). In each row below the lower index is \(1/p\). To compare the instruments use the external coordinate \(A=a^{1/p}\) on \textbf{every} label, including the answer. Write \(B=b^{1/p}\). The last column gives the answer in that coordinate.

\begingroup\small\renewcommand{\arraystretch}{1.22}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.26}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.42}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.32}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Profile \(h(a)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Behavior of \(h(1+t)\) as \(t\downarrow0\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Transformed answer
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((\log a)^p\) & \(\sim t^p\) & \(\log A/\log B\) \\
\((a-1)^p\) & \(t^p\) & \((A^p-1)/(B^p-1)\) \\
\((a^{1/p}-1)^p\) & \(\sim p^{-p}t^p\) & \((A-1)/(B-1)\) \\
\end{longtable}
\endgroup

The expansions follow from differentiation at one. The last column follows by substituting \(a=A^p,b=B^p\) and taking the \(p\)th root of the ratio. In these coordinates the limiting law is ordinary addition. The \emph{original} addition is represented by
\[
 C_p(X,Y)=(X^p+Y^p)^{1/p}.
\]

By \hyperref[res:5.1]{\mbox{Proposition~5.1}} in the transformed structure, defining \(C_p\) is equivalent to defining \(X\mapsto X^p\). Indeed \hyperref[eq:5.1]{(5.1)} uses the already available coordinate addition and the proposed \(C_p\). This reversal of roles is useful in all three rows.

\textbf{First row (a definable number).} The transformed table has exactly the definable relations on positive tuples of the real exponential field, with the corresponding parameters. In one direction write the table with logarithms. In the other, the table for \(\log\) gives positive addition by \hyperref[eq:4.2]{(4.2)} and the inverse \(J_A(t)=A^t\). The right derivative at \(t=1\) divided by \(A\) gives \(\log A\) for \(A>1\). Invert to obtain the exponential on positive arguments.

For completeness a pair \((u,v)\) of positives represents \(u-v\). Equality is \(u+v'=u'+v\), order is the corresponding strict comparison, and multiplication is represented by \((uu'+vv',uv'+vu')\). The exponential of a difference is the ratio of exponentials. A positive \(r\) is embedded by \((r+1,1)\). This translates unrestricted field quantifiers without extra constants.

It follows that \(C_p\) is parameter-free definable exactly when \(p\) is parameter-free definable in the real exponential field. Necessity follows already from the point \(C_p(1,1)=2^{1/p}\) by taking \(\log 2/\log C_p(1,1)\). Sufficiency follows from exponentiation. With the original point \(2\) named, the transformed parameter is precisely \(2^{1/p}\), so this construction is uniform. Without parameters only countably many \(p\) work, since there are countably many formulas, and infinitely many work by rationality.

\textbf{Second row (a visible derivative).} In the transformed arithmetic put \(q_B(A)=(A^p-1)/(B^p-1)\). Both
\[
 D_B(A)=\lim_{z\downarrow A}\frac{q_B(z)-q_B(A)}{z-A},
 \qquad E_B=\lim_{z\downarrow1}\frac{q_B(z)}{z-1}
\]
are definable. The second formula does not evaluate the table at the endpoint. Direct differentiation gives \(D_B(A)/E_B=A^{p-1}\). Multiplication by \(A\) supplies \(A^p\) above one. Fix one and extend below it by reciprocation. Any \(B>1\) gives the same result and can be quantified away. One formula therefore works for every \(p\) without a named point.

\textbf{Third row (algebraic complexity).} The transformed table is semialgebraic. Conversely it defines positive arithmetic, hence every semialgebraic relation on positive tuples with the appropriate real parameters, by the difference construction. We recall the degree argument underlying \cite[Lemma~11 and Theorems~12--13]{25}.

\phantomsection\label{res:5.2}\textbf{Lemma~5.2.} If a Boolean combination of polynomial sign tests of degree at most \(N\) defines the graph of \(X^p\) on \(D\), then \(p=m/n\) in lowest terms with \(m,n\le N\).

\textbf{Proof.} Remove identically zero polynomials. At each graph point some remaining polynomial vanishes, since otherwise the formula is locally constant. At least one polynomial vanishes at infinitely many graph points with \(1\le X\le2\). These have an accumulation point in the analytic domain. Substitution \(X=e^t\) gives an identity
\[
 \sum_{i,j}a_{ij} e^{(i+pj)t}=0.
\]

Distinct real exponentials are linearly independent, as one sees by dividing by the largest exponential and sending \(t\) to infinity, then repeating. Thus two distinct monomials have \(i+pj=i'+pj'\). The second indices differ, and \(p=(i'-i)/(j-j')\). Both differences have absolute value at most \(N\).~\(\square\)

Quantifier elimination for real closed fields \cite{Se} gives such a description with parameters for any single proposed definition. Thus ordinary addition is definable in an individual member if and only if \(p\) is rational, whether or not parameters are allowed. For a uniform formula with parameter variables, eliminate quantifiers \textbf{before} specializing them in the fixed third-row table. The resulting degree bound is independent of the parameter tuple. Specialization can remove terms but cannot raise the degree. Only finitely many positive rationals remain possible.

Conversely for a finite set of positive rational exponents, the transformed value of the named original \(2\) selects one of the distinct algebraic numbers \(2^{1/p}\). Each can be tested by a fixed equation of positive powers. A finite disjunction now selects the correct formula. Without parameters the common transformed structure would have to assign two different answers at \((1,1)\) for two different exponents. Thus a nonempty family admits a common parameter-free definition precisely for a single rational exponent.

\subsection{5.3 How a fixed power differs from a family}\label{how-a-fixed-power-differs-from-a-family}

There is a useful comparison with Miller's work on definable powers \cite{Mi1,Mi2}. Suppose the ordered real field is available and a definable family contains infinitely many distinct positive powers, every member being a positive power on \(D\). A logarithm can be extracted even if the parameter set contains no interval \cite{25}.

For each member \(\mu(x)=x^r\) replace it by \(\nu=\mu\circ(\mathrm{id}\cdot\mu)^{-1}\), where the product of functions is pointwise. This gives \(\nu(x)=x^{r/(1+r)}\). The derivative \(\nu'(1)\) is its exponent. An infinite subset of \((0,1)\) has arbitrarily small positive pairwise differences by finite subdivision. For \(x>1\) take the limit
\[
 \frac{\nu_i(x)/\nu_j(x)-1}{\nu_i'(1)-\nu_j'(1)}
 \ \longrightarrow\ \log x
\]
as the denominator tends to zero through positive values. The quotient depends only on that difference \(\delta\), being \((x^\delta-1)/\delta\). Thus the restricted limit is nonvacuous and is expressed by quantifying over all pairs of indices with sufficiently small positive difference. The argument illustrates why a list of separate formulas for rational powers cannot simply be treated as a definable family.

\section{6. Oscillation as a source of arithmetic}\label{oscillation-as-a-source-of-arithmetic}

\subsection{6.1 A perfect doubling test}\label{a-perfect-doubling-test}

Let \(k=2\pi/\log2\) and \(0<\epsilon<1/k\). Define
\[
 g(u)=u\exp(\epsilon\sin(k\log u)),\qquad h(a)=g(\log a).
\]

The derivative of \(g\) is the positive exponential factor times \(1+\epsilon k\cos(k\log u)>0\). The bounds \(e^{-\epsilon}u\le g(u)\le e^\epsilon u\) give surjectivity. Doubling is exact. In contrast,
\[
 \log\frac{g(3u)}{3g(u)}
 =2\epsilon\sin(k\log3/2)\cos(k\log u+k\log3/2).
\]

The first sine is nonzero by irrationality of \(\log_2 3\). Choose phases making the cosine \(1\) and \(-1\) and multiply the corresponding \(u\) by \(2^n\) with \(n\to\pm\infty\). This gives distinct subsequential limits at both ends. In fact \(g(cu)=cg(u)\) for every \(u\) precisely for \(c\in2^{\mathbb Z}\), since equality of the two sines for all phases forces \(k\log c\in2\pi\mathbb Z\).

Such profiles belong to the broader study of regularly log-periodic functions \cite{Kev}. Here we use an exact identity at all scales in a subgroup. Asymptotic periodicity alone would not justify the universal equation below.

\subsection{6.2 Detecting a discrete group without logarithms}\label{detecting-a-discrete-group-without-logarithms}

\phantomsection\label{res:6.1}\textbf{Theorem~6.1 (periodic profiles, \cite[Theorem~14]{25}).} Let \(q\) be continuous, periodic and nonconstant on \(\mathbb R\), and suppose \(g(u)=u\exp(q(\log u))\) is strictly increasing on \(D\). For \(h(a)=g(\log a)\) both tests of \hyperref[res:4.1]{\mbox{Theorem~4.1}} fail. Uniformly in this class, \(M_h\) defines ordinary addition, positive real exponentiation and \(\mathbb N_{>0}\).

\textbf{Proof (\hyperref[detecting-a-discrete-group-without-logarithms]{Sections~6.2}--\hyperref[returning-to-the-numerical-labels]{6.4}).} Boundedness of \(q\) again gives a homeomorphism. If \(g(nu)/g(u)\) has a limit at either end, periodicity in \(\log u\) forces the ratio to be constant. The increment \(q(v+\log n)-q(v)\) is then constant, hence zero by iteration and boundedness. Two successful ratios would give a dense group of periods and force constancy. At each endpoint at least one of the two ratios therefore has no limit. One ratio can still be constant, as doubling was in \hyperref[a-perfect-doubling-test]{Section~6.1}.

For \(t>0\) let \(\sigma_t(x)\) be the unique \(y\in U\) with \(R_h(y,x,t)\). By \hyperref[eq:4.1]{(4.1)} the following test is available,
\[
 \mathcal P=\{t:\ \forall x,y\in U,\
 \sigma_t(xy)=\sigma_t(x)\sigma_t(y)\}.
\]

In natural logarithmic coordinates the tested function becomes \(u\mapsto g^{-1}(tg(u))\). The test says it is additive on \(D\). It is increasing, so has the form \(\lambda u\) with \(\lambda>0\) by evaluating on rational multiples of one and using density. Consequently
\[
 t=\lambda\exp(q(v+\log\lambda)-q(v))\qquad(v\in\mathbb R).
\]

The constant increment vanishes as before. Conversely each period \(\log t\) gives \(\sigma_t(x)=x^t\). The periods form a closed subgroup of \(\mathbb R\). If positive periods approached zero, their multiples would be dense. Hence there is a least positive period \(\tau\), and division with remainder gives all periods as \(\tau\mathbb Z\). Thus
\[
 \mathcal P=c^{\mathbb Z},\qquad c=\min(\mathcal P\cap U)=e^\tau.
\]

No value of \(q\) or \(\tau\) has been named.

\subsection{6.3 A variable scale and a code for squares}\label{a-variable-scale-and-a-code-for-squares}

Continue the proof on labels \(a\ge1\), using the external coordinate \(\ell(a)=\log_c a\). Multiplication of labels represents addition on \([0,\infty)\). The labels \(1,c\) represent zero and one. The nonnegative integers are represented by \(\mathcal P\cap[1,\infty)\). Most importantly, a single relation provides
\[
 S_i(u)=c^i u\qquad(i\in\mathbb N_0,\ u\ge0).
\]

Indeed the label of \(i\) is \(t=c^i\), and applying \(\sigma_t\) to the label of \(u\) multiplies its coordinate by \(t\). At the label \(1\) return \(1\) separately. Thus even the coordinate number \(c\) is available as \(S_1(1)\), whose label is \(c^c\), strictly larger than \(c\) since \(c>1\).

In the rest of this subsection numbers denote coordinates. Floors exist using the integer predicate and order. Put \(p_i=\lfloor S_i(1)\rfloor\). Choose the least positive integer \(K\) such that \(S_K(1)\ge8\), then the least \(i_0\ge0\) in \(\mathbb N_0\) such that \(p_{i+1}-p_i\ge K\) for all integers \(i\ge i_0\). Existence follows from \(c^i(c-1)\to\infty\). The indices \(r_m=p_{i_0+m}\) use only operations already available. In particular they require no multiplication by a variable integer.

For each real \(v\ge0\) define
\[
 B_v=\{m\in\mathbb N_0:\ S_{r_m}(v)-\lfloor S_{r_m}(v)\rfloor\ge1/2\}.
\]

Every subset of \(\mathbb N_0\) occurs. To prescribe the bit at \(m\), require \(S_{r_m}(v)\) to lie in an integer translate of \([0,1/4]\) for zero or \([1/2,3/4]\) for one. Begin with translate zero. The inverse image interval chosen at step \(m\) has image at the next scale of length
\[
 c^{r_{m+1}-r_m}/4\ge2.
\]

It contains a whole interval with consecutive integer endpoints, so the next closed subinterval can be chosen inside the preceding one after inversion. Compactness of the initial interval supplies a point in their intersection. The construction proves existence of codes. The formula uses only a real variable \(v\).

Select codes for which \(0,1\in B_v\), every member has a next member, and consecutive triples \(a<b<d\) satisfy \(d-b=b-a+2\). Consecutiveness is the absence of an intervening member. The gaps must be \(1,3,5,\ldots\) and the successive members \(0,1,4,9,\ldots\). They are unbounded, so no additional member can occur. A code exists by the preceding paragraph. Existential quantification over these codes defines the squares. The square \(n^2\) is the unique square whose next square differs by \(n+n+1\). Finally
\[
 2z+n^2+m^2=(n+m)^2
\]
defines the integer product \(z=nm\).

\subsection{6.4 Returning to the numerical labels}\label{returning-to-the-numerical-labels}

For positive coordinates \(x,y\) define the supremum of
\[
 \left\{S_{i+j}^{-1}(kl):
 \begin{array}{l}
 i,j,k,l\in\mathbb N_0,\\
 S_i^{-1}(k)<x,\ S_j^{-1}(l)<y
 \end{array}\right\}.
\]

Each candidate is \((kc^{-i})(lc^{-j})\). For fixed \(i,j\) choose the largest permitted \(k,l\), allowing zero. Then the difference from \(xy\) is at most \(yc^{-i}+xc^{-j}\), including exact grid endpoints. The supremum is therefore \(xy\). Handle zero by a separate clause. Only the already defined integer multiplication appeared inside the set.

To define powers with a variable positive integer exponent, encode pairs of integers by \((i+j)^2+j\). For fixed sum \(s\) the codes lie between \(s^2\) and \(s^2+s<(s+1)^2\), so the encoding is injective. A code \(B_v\) can now store any finite sequence of nonnegative integers. To express \(b=a^n\) for positive integers require exactly one value at each index \(0\) through \(n\), initial value one, final value \(b\), and the recurrence of multiplication by \(a\). Induction verifies the formula. Values outside the specified indices do not matter.

For real \(u>0\) obtain \(u^n\) as the supremum of \(a^n/b^n\) over positive rational \(a/b<u\). For \(u>1\) and \(t>0\) take the supremum of positive \(z\) satisfying \(z^n=u^m\) for some positive integers \(m,n\) with \(m/n<t\). Density and continuity give \(u^t\). At one and below one use the constant value and reciprocals, respectively.

For an original label \(x>1\) compute in the coordinate arithmetic the power with base \(S_1(1)\) and exponent represented by \(x\). Call the resulting label \(j(x)\). Its coordinate is
\[
 \ell(j(x))=c^{\ell(x)}=x.
\]

Put \(j(1)=c\). For \(x<1\) use the coordinate reciprocal of the value represented by \(j(1/x)\). This gives a bijection from \(D\) onto \(U\). Pulling back coordinate addition and powers gives the claimed operations, and \(j(x)\in\mathcal P\cap U\) detects the positive integers. All choices in the formulas were unique or existentially quantified.~\(\square\)

The discrete set alone accounts for only part of the construction. The variable action \(S_i\) supplies the increasingly fine scales used to encode subsets. In an expansion of the real field, Hieronymi \cite{Hi} obtains the integers from a closed discrete set with a definable map from a finite power of that set whose image is somewhere dense. At the start of \hyperref[a-variable-scale-and-a-code-for-squares]{Section~6.3} only coordinate addition and order are available, so that real-field criterion cannot yet be applied. Hieronymi and Tychonievich \cite[Theorem A]{HT} also obtain definability of arbitrary subsets of powers of a discrete set, under hypotheses involving a dense image and a further selection function. The nested intervals here verify coding directly. They require neither a rational value of \(c\) nor a separate assumption about a dense image.

\section{7. Elapsed time and the freedom of an Abel coordinate}\label{elapsed-time-and-the-freedom-of-an-abel-coordinate}

An increasing homeomorphism \(A:I\to J\) between intervals is an Abel coordinate for \(f:I\to I\) if \(A(f(x))=A(x)+1\). Its numerical observation is \(\Delta_A(x,y)=A(y)-A(x)\). Its coincidence observation is the relation
\[
 Q_A(x,y,z,w)\quad\Longleftrightarrow\quad
 \Delta_A(x,y)=\Delta_A(z,w).
\]

The orientation of both differences can be reversed without changing \(Q_A\). The numerical observation is a special case of the additive Sincov equation \cite{Gr}. Indeed any real table satisfying \(d(x,y)+d(y,z)=d(x,z)\) has \(d(x,y)=d(o,y)-d(o,x)\) for a chosen \(o\). Monotonicity and continuity of the resulting coordinate require separate hypotheses.

\subsection{7.1 What a single relation determines}\label{what-a-single-relation-determines}

If \(B(g(y))-B(g(x))=A(y)-A(x)\), fixing \(x\) gives \(B\circ g=A+s\). If only coincidences are preserved, \(L=B\circ g\circ A^{-1}\) satisfies
\[
 L((u+v)/2)=\tfrac12(L(u)+L(v)).
\]

Indeed the two halves have equal increments. For continuous \(L\), iteration gives interpolation at dyadic fractions, then at all fractions by density. For any three distinct ordered inputs, the corresponding three points of the graph are collinear. Fixing two of them determines the coefficients globally. This is the interval-scale phenomenon of difference measurement \cite[Chapter 4]{KLLT}. The slope can be negative for a decreasing comparison and zero for a constant one.

\phantomsection\label{res:7.1}\textbf{Lemma~7.1 (one-sided preservation).} Suppose \(J\) is an open right ray, possibly the whole line. If \(L:J\to\mathbb R\) is nonconstant, bounded below and carries equal differences to equal differences, then \(L(t)=rt+s\) with \(r>0\).

\textbf{Proof.} For each \(d>0\) the increment at distance \(d\) is independent of the starting point. A negative increment repeated indefinitely violates the lower bound. Thus \(L\) is nondecreasing. Any zero increment forces constancy on every segment of length \(d\), hence everywhere. The increments are additive on positive lengths and increasing, so they equal \(rd\) by rational approximation with \(r>0\). Fix a starting point and compare in either direction.~\(\square\)

A positive-height self-map preserving numerical differences on \((0,\infty)\) can thus be any translation by \(s\ge0\). For coincidences it can be \(t\mapsto rt+s\) with \(r>0,s\ge0\). Surjectivity removes the translation freedom in both lists. It leaves the scale freedom in the second.

\subsection{7.2 The exponential threshold}\label{the-exponential-threshold}

Write \(E_b(x)=b^x\) and \(\eta=e^{1/e}\). For \(b>1\) the fixed point equation on \(U\) is \(\log x/x=\log b\). The left side increases to \(1/e\) at \(e\) and decreases to zero. For \(1<b\le\eta\) a fixed point precludes an Abel coordinate on all of \(U\). For \(b>\eta\), \(E_b(x)>x\) there. The orbit \(x_n=E_b^n(1)\) increases without bound, since a finite limit would be fixed.

Choose any increasing homeomorphism \([1,b]\to[0,1]\). On \([x_n,x_{n+1}]\) pull it back by \(E_b^{-n}\) and add \(n\). The endpoint prescriptions agree and give a normalized coordinate on \(U\). Every increasing Abel coordinate on \(U\) has finite lower endpoint because
\[
 \lim_{x\downarrow1}A(x)=A(b)-1.
\]

Its range is unbounded above by iteration. Translation therefore normalizes the range to \(D\). For every base \(b>1\) a corresponding construction works sufficiently far to the right, starting above the largest fixed point if one exists.

\subsection{7.3 Two clocks for the same map}\label{two-clocks-for-the-same-map}

For two normalized coordinates of the same map put \(F=B\circ A^{-1}\). Then \(F(t)=t+w(t)\) with continuous one-periodic \(w\). The extension to all real phases is well-defined by shifting the argument far enough to the right. If \(w\) is constant it vanishes by normalization.

Suppose \(w\) is nonconstant and a nonconstant self-map preserves both coincidence relations. In the two time coordinates it acts by \(rt+s\) and \(Rt+S\) with positive slopes and nonnegative shifts. Then
\[
 rt+s+w(rt+s)=Rt+Rw(t)+S.
\]

Boundedness gives \(r=R\). The oscillation of \(w\) on any right ray equals the oscillation on a whole period. Comparing oscillations gives \(r=1\). Iterating \(w(t+s)-w(t)=S-s\) gives \(S=s\) by boundedness. Thus precisely the nonnegative periods remain \cite[Proposition~14]{22}. As in \hyperref[detecting-a-discrete-group-without-logarithms]{Section~6.2}, the period group of the nonconstant continuous \(w\) is closed and discrete. Since it contains one, its least positive element is \(1/m\) for some positive integer \(m\). In particular every positive integer shift survives. The next section explains why changing the underlying exponential forces a different result.

\section{8. Two exponential clocks determine a scale}\label{two-exponential-clocks-determine-a-scale}

Here is the rigidity theorem of \cite{22} in a form emphasizing the role of one-way preservation. Throughout this section all coordinates are increasing homeomorphisms onto intervals. Superscripts on maps indicate iteration, except that \(g^{\times4}\) applies \(g\) separately to the four entries of a quadruple.

\phantomsection\label{res:8.1}\textbf{Theorem~8.1 (two equality relations, \cite[Theorem~11 and Corollary~12]{22}).} Let \(1<b<c\) and \(\beta,\gamma>1\). Choose Abel coordinates \(A_b,A_c,B_\beta,B_\gamma\) on invariant open right rays for the indicated exponential maps. The last two coordinates are indexed by position even if the bases agree. On a common source tail \(V\) let \(g\) be any nonconstant map into the intersection of the target domains. Suppose every quadruple in \(V\) satisfies
\[
 Q_{A_b}\ \Longrightarrow\ Q_{B_\beta}\circ g^{\times4},
 \qquad
 Q_{A_c}\ \Longrightarrow\ Q_{B_\gamma}\circ g^{\times4}.
\]

Then \(g\) is strictly increasing on \(V\), \(\beta=b,\gamma=c\), and \(g\) equals the identity on a tail. Corresponding coordinates differ by constants there. If all four bases exceed \(\eta\) and the domains and \(V\) are \(U\), these conclusions hold throughout \(U\).

The two relations never compare an entry of the first table with an entry of the second. In particular, equality of their units of time is not supplied in the data. Constants preserve all true coincidences, explaining the nonconstancy hypothesis.

\textbf{Proof of \hyperref[res:8.1]{\mbox{Theorem~8.1}} (\hyperref[an-estimate-independent-of-the-depth]{Sections~8.1}--\hyperref[a-simultaneous-conjugacy]{8.5}).}

\subsection{8.1 An estimate independent of the depth}\label{an-estimate-independent-of-the-depth}

For \(a,d>1\) let \(h=\log d/\log a\). We claim that for all sufficiently large \(x\) and every integer \(n\ge1\),
\[
 E_a^n(hx-C)\le E_d^n(x)\le E_a^n(hx+C)
 \tag{8.1}\label{eq:8.1}
\]
with a fixed \(C>0\). Choose \(a^{-C}<\min(1,h)\) and \(a^C>\max(1,h)\). For \(l_\pm(x)=hx\pm C\),
\[
 E_a(l_-(x))=a^{-C}E_d(x)\le l_-(E_d(x)),\qquad
 E_a(l_+(x))=a^C E_d(x)\ge l_+(E_d(x))
\]
eventually. Choose the threshold so \(E_d(x)>x\) above it. Induction keeps the two iterates on the appropriate sides of \(l_\pm(E_d^j(x))\). At depth \(n-1\) apply \(E_a\) once more and use \(a^{-C}<1<a^C\). This last step removes the affine maps from the target of the inequalities.

Consequently any two such Abel heights differ by \(O(1)\) at infinity. Indeed fix a sufficiently large \(x_0\) and use \(z_n=E_d^n(x_0)\). The \(a\)-height of \(z_n\) minus \(n\) is trapped between two fixed heights by \hyperref[eq:8.1]{(8.1)}, and its \(d\)-height minus \(n\) is constant. Monotonicity on \([z_n,z_{n+1}]\) enlarges the resulting bound by at most one on either side.

\subsection{8.2 Why the point map is increasing}\label{why-the-point-map-is-increasing}

Write \(Y_1=B_\beta\circ g\) and \(Y_2=B_\gamma\circ g\). If either is bounded below, \hyperref[res:7.1]{\mbox{Lemma~7.1}} applied in its source coordinate proves strict increase of \(g\). On the full domain this is automatic. For general rays suppose both are unbounded below.

Consider a target coordinate \(B\) with base \(a\) and domain \((M,\infty)\). If \(M=-\infty\), then \(B(y)=B(a^y)-1\) has finite limit \(B(0)-1\) at the left end. For finite \(M\) invariance gives \(a^M\ge M\). Strict inequality would again give a finite limit. Thus \(M=a^M>1\), and unboundedness below on the image forces \(\inf g(V)=M\). The two targets have a common endpoint \(u\) and equal bases \(u^{1/u}\). Their ranges are all of \(\mathbb R\). It follows that
\[
 Y_2-Y_1=\psi\circ Y_1,\qquad
 \psi(t)=B_\gamma(B_\beta^{-1}(t))-t
\]
with \(\psi\) continuous and one-periodic.

Equality preservation gives a constant \(a_0=Y_1(E_b(x))-Y_1(x)\) on a tail. It also gives an additive function \(\lambda\) on \(\mathbb R\) such that
\[
 Y_2(y)-Y_2(x)=\lambda(A_c(y)-A_c(x)).
\]

All real differences occur, and additivity follows by taking three sufficiently high source heights with two prescribed successive differences. There is no regularity assumption on \(\lambda\). Set \(\delta(x)=A_c(E_b(x))-A_c(x)\). Then
\[
 \lambda(\delta(x))=a_0+\psi(Y_1(x)+a_0)-\psi(Y_1(x))
\]
is bounded. The continuous function \(\delta\) cannot be constant on a tail. Otherwise both maps would be translations in \(A_c\) there and would commute, whereas
\[
 \frac{\log E_b(E_c(x))}{\log E_c(E_b(x))}
 =\frac{\log b}{\log c}(c/b)^x\longrightarrow\infty.
\]

Hence \(\lambda\) is bounded on a nondegenerate interval. Taking differences bounds it near zero. If \(|\lambda(t)|\le C\) for \(|t|<r\), then \(|\lambda(t)|\le C/n\) for \(|t|<r/n\), by applying the bound to \(nt\). Continuity and rational density give \(\lambda(t)=\rho t\) with \(\rho\ne0\).

On \(x_n=E_b^n(x_0)\) for large fixed \(x_0\), \(Y_1(x_n)=Y_1(x_0)+na_0\) and \(A_c(x_n)=n+O(1)\) by \hyperref[an-estimate-independent-of-the-depth]{Section~8.1}. Boundedness of \(Y_2-Y_1\) gives \(a_0=\rho\). For some constant \(C_0\),
\[
 \psi(Y_1(x_0)+n\rho)=\rho(A_c(x_n)-n)+C_0.
\]

The right side is strictly monotone because \(E_b(x_n)<E_c(x_n)\). The left side returns arbitrarily close to its initial value along a subsequence, since \(n\rho\) approaches integers along a subsequence. For rational \(\rho\) use multiples of a denominator. For irrational \(\rho\) apply the pigeonhole principle to the first \(N+1\) fractional parts in \(N\) equal bins. The positive index differences are unbounded as the error tends to zero. A strictly monotone sequence stays at least its first step away from its initial value after that step. This contradiction proves strict increase.

\subsection{8.3 The two slopes coincide}\label{the-two-slopes-coincide}

In either time coordinate the induced map is now increasing and preserves equal differences. Its increments are increasing additive functions of positive length, as in \hyperref[res:7.1]{\mbox{Lemma~7.1}}. Thus
\[
 Y_1=rA_b+s,\qquad Y_2=RA_c+S,\qquad r,R>0.
 \tag{8.2}\label{eq:8.2}
\]

In particular \(g(x)\to\infty\). Apply the bounded height comparison of \hyperref[an-estimate-independent-of-the-depth]{Section~8.1} first at \(x\) and then at \(g(x)\). Subtracting the two equations gives \((r-R)A_b(x)=O(1)\), so \(r=R\).

One might now try to substitute an iterate of depth \(rn\) in a target equation. At this point \(r\) need not be rational. Even a small error in height can make a large error in position. The order in which the comparison and the limiting operation are performed resolves this difficulty.

\subsection{8.4 Cancellation before passage to a limit}\label{cancellation-before-passage-to-a-limit}

Choose positive integers \(n_j,m_j\to\infty\) with \(\epsilon_j=rn_j-m_j\to0\) by the approximation just used. In target position \(i=\beta,\gamma\) put
\[
 W_{i,j}(z)=B_i^{-1}(B_i(z)+\epsilon_j).
\]

For each fixed interior \(z\) the expression exists eventually and tends to \(z\). From \hyperref[eq:8.2]{(8.2)},
\[
 g(E_b^{n_j}(x))=E_\beta^{m_j}(W_{\beta,j}(g(x))),
\]
and the analogous identity holds for \(c,\gamma\). Both sides have the same target height. Take \(k=\log c/\log b>1\) and \(K=\log\gamma/\log\beta>0\). Use \hyperref[eq:8.1]{(8.1)} for both pairs, with constants \(C,C'\). Fix \(x\) sufficiently large and put
\[
 u_j^\pm=W_{\beta,j}(g(kx\pm C)),\qquad
 v_j=W_{\gamma,j}(g(x)).
\]

For all sufficiently large \(j\),
\[
 E_\beta^{m_j}(u_j^-)\le E_\gamma^{m_j}(v_j)
 \le E_\beta^{m_j}(u_j^+).
\]

The middle value also lies between \(E_\beta^{m_j}(Kv_j-C')\) and \(E_\beta^{m_j}(Kv_j+C')\). Comparing lower bounds with opposite upper bounds and canceling the increasing iterates gives \(u_j^-\le Kv_j+C'\) and \(u_j^+\ge Kv_j-C'\). Only now let \(j\) tend to infinity. Thus
\[
 g(kx-C)\le Kg(x)+C',\qquad g(kx+C)\ge Kg(x)-C'.
 \tag{8.3}\label{eq:8.3}
\]

The first inequality excludes \(K<1\) by unboundedness and \(kx-C>x\) eventually. If \(K=1\), the target maps agree and direct cancellation gives \(u_j^-\le v_j\). This would imply \(g(kx-C)\le g(x)\). Hence \(K>1\).

Choose \(1<k_-<k<k_+\) and \(1<K_-<K<K_+\). By monotonicity and \hyperref[eq:8.3]{(8.3)}, eventually
\[
 g(k_-x)\le K_+g(x),\qquad g(k_+x)\ge K_-g(x).
\]

Starting at large fixed \(x_0\), iterate the first inequality \(\lceil\log_{k_-}(x/x_0)\rceil\) times and the second \(\lfloor\log_{k_+}(x/x_0)\rfloor\) times. This bounds \(g(x)\) above and below by positive multiples of positive powers of \(x\). In particular \(\log_b x<g(x)<b^x\) eventually. The Abel equation gives \(|A_b(g(x))-A_b(x)|\le1\). Replacing the first height by \(B_\beta(g(x))\) costs only a bounded error. Equation \hyperref[eq:8.2]{(8.2)} now forces \(r=1\).

\subsection{8.5 A simultaneous conjugacy}\label{a-simultaneous-conjugacy}

The unit slopes imply \(gE_b=E_\beta g\) and \(gE_c=E_\gamma g\) eventually. Put
\[
 \theta(t)=\exp(\exp t),\quad p_a=-\log\log a,\quad f_p(t)=e^t-p.
\]

Then \(\theta f_{p_a}=E_a\theta\) by substitution. Thus \(h=\theta^{-1}g\theta\) intertwines \(f_p,f_q\) with \(f_P,f_Q\), where \(p=p_b>q=p_c\) and \(P=p_\beta>Q=p_\gamma\), the latter inequality following from \(K>1\) in \hyperref[cancellation-before-passage-to-a-limit]{Section~8.4}. Write \(\Delta=p-q\), \(D'=P-Q\). Since \(f_q=f_p+\Delta\) and \(f_p\) covers a tail, \(h(y+\Delta)=h(y)+D'\) there. Also
\[
 h(-p+e^\Delta(y+p))=-P+e^{D'}(h(y)+P),
\]
by writing \(y=f_p(t)\) and applying the intertwining to \(f_p(t+\Delta)\).

The translation identity and monotonicity give \(h(y)=(D'/\Delta)y+O(1)\) by bounding the periodic remainder on one interval. Comparing the linear terms in the dilation identity gives \(e^\Delta=e^{D'}\), hence \(\Delta=D'\). The bounded remainder \(R(y)=h(y)+P-(y+p)\) now satisfies
\[
 R(-p+e^\Delta(y+p))=e^\Delta R(y).
\]

Starting far enough to the right, all forward iterates remain in the tail. Boundedness forces \(R(y)=0\). Substituting \(h(y)=y+p-P\) in \(hf_p=f_Ph\) gives \(e^y=e^{y+p-P}\), so \(p=P\) and \(q=Q\). This identifies both bases and gives the identity on a tail.

On the full domain each orbit of \(E_b\) eventually enters that tail. The identity \(E_b^n(g(x))=g(E_b^n(x))=E_b^n(x)\) and injectivity propagate the conclusion back to \(x\). Equation \hyperref[eq:8.2]{(8.2)} identifies the coordinates up to constants wherever identity holds. This proves \hyperref[res:8.1]{\mbox{Theorem~8.1}}.~\(\square\)

The theorem determines a map by requiring it to preserve all true quadruples. It supplies no formula quantifying over arbitrary maps. The difference matters even in the ordered multiplicative group with \(2\) named, as \hyperref[res:3.1]{\mbox{Proposition~3.1}} showed.

\section{9. Named graphs and bounded neighborhoods}\label{named-graphs-and-bounded-neighborhoods}

For \(b>\eta\) let \(T_b\) be normalized Kneser tetration. We first use only its positive restriction, an increasing real analytic bijection \(D\to U\) with positive derivative. Its inverse on \(U\) is \(A_b\), and
\[
 T_b(1)=b,\qquad T_b(t+1)=b^{T_b(t)}.
\]

The normalization \(T_b(0)=1\) refers to the analytic extension. Zero is not in the present structure. For the analytic construction and its uniqueness conditions see Kneser \cite{Kn}, Trappmann and Kouznetsov \cite{TK} and \cite{1}. The real recurrence and normalization alone permit other choices, as the fundamental interval construction in \hyperref[elapsed-time-and-the-freedom-of-an-abel-coordinate]{Section~7} suggests.

For \(B\subseteq(\eta,\infty)\) compare
\[
 \mathcal N_B=(D;(G_b)_{b\in B}),\qquad
 \mathcal V_B=(D;P_B),
\]
where \(G_b(t,y)\) means \(T_b(t)=y\) and \(P_B(b,t,y)\) means \(b\in B\) and \(G_b(t,y)\). There is no order symbol. In the first structure a subscript is part of a symbol. In the second it is an element of the domain. The expression \(\exists b\,P_B(b,t,y)\) is a formula even when \(B\) is uncountable. A disjunction of \(G_b(t,y)\) over an infinite set of subscripts is not a first-order formula.

\subsection{9.1 The local information used by a formula}\label{the-local-information-used-by-a-formula}

Let \(X\) be any set with unary predicates and graphs of partial injections \(f_i:X\rightharpoonup X\). For a fixed formula keep only the finitely many symbols occurring in it. Replace each parameter by a singleton predicate and quantify a variable over that singleton. If \(k\) graphs remain, the undirected graph connecting distinct inputs and outputs has degree at most \(2k\). Unary predicates add no edges. Distance between components is infinite. A ball carries all induced relations, including edge directions, names and unary colors.

We use the formula form of Gaifman's locality theorem \cite{Ga}. In a finite relational language a formula is equivalent to a Boolean combination of local formulas around its free tuple and basic local sentences. Inside one fixed structure the sentences have fixed truth values. Consequently for a binary formula there is a radius \(r\) such that the induced union of the two radius-\(r\) balls with ordered distinguished centers determines truth. Shorter distances from the centers can be checked there since their witnessing paths remain in the balls.

For distance greater than \(2r+1\) the balls are disjoint and no edge connects them. Thus the two separate rooted isomorphism types suffice. There are only finitely many such types by the uniform degree bound and finite vocabulary. This is the exact locality consequence needed below.

\phantomsection\label{res:9.1}\textbf{Proposition~9.1 (locality for functions, \cite[Theorem~2]{23}).} In such a structure no infinite subset of \(X\) admits a definable strict linear order. For each definable partial unary function \(s\) there are a finite set \(E\subset X\) and finitely many words \(w_i\) in the maps and partial inverses such that for each \(x\) in the domain,
\[
 s(x)\in E\quad\text{or}\quad s(x)=w_i(x)
 \quad\text{for some word defined at }x.
\]

Parameters and arbitrary unary predicates are allowed.

\textbf{Proof.} For the order formula some rooted type occurs infinitely often on the putative ordered set. Two points of that type can be chosen farther apart than \(2r+1\), since each ball of this radius is finite. Interchanging their centers leaves truth unchanged, contradicting strict totality.

For the graph formula take its own radius \(r\), let \(m=2r+1\) and bound the cardinality of every \(m\)-ball by \(N\). Collect in \(E\) all points whose rooted \(r\)-type occurs at most \(N+1\) times. This is a finite union of finite sets. If \(s(x)=y\notin E\) is outside the \(m\)-ball of \(x\), there is a second point \(y'\) of the same type also outside that ball. The two marked unions give the same answer, violating uniqueness. Thus every remaining output can be reached by a path of length at most \(m\). Following its edges gives a word in the finite alphabet of maps and inverses, including the empty word.~\(\square\)

For the stronger assertion excluding infinite interpreted orders on quotients of definable tuple sets one can use mutual algebraicity \cite{La}. Each atomic graph has fibers of size at most one in either direction. Unary predicates also satisfy the atomic criterion. The closure and stability results in \cite[Proposition~2.7 and Corollary~3.4]{La} give stability for the resulting structure. An interpreted order would pull back on representatives to a formula with arbitrarily long finite order patterns. The two-center proof above addresses only the stated one-variable version and also gives an explicit restriction on functions.

\subsection{9.2 Consequences and a limitation}\label{consequences-and-a-limitation}

A nonempty named family gives \(U\) by the range of any graph. Addition would give order by positive differences. Multiplication would give order by testing \(y/x\in U\). Binary exponentiation would give multiplication by naming a single \(a>1\) and testing \((a^x)^y=a^z\). If the family is empty we may enlarge it by one graph to obtain the same impossibility conclusions.

Successor is different. Its graph is itself a partial-injection graph in the sense of \hyperref[res:9.1]{\mbox{Proposition~9.1}}, even though it is total as a function. The structure with just successor therefore witnesses the failure of any deduction from absence of order to absence of successor. One has to inspect the words allowed by the particular generators.

\subsection{9.3 From a finite list to one total word}\label{from-a-finite-list-to-one-total-word}

\phantomsection\label{res:9.2}\textbf{Theorem~9.2 (analytic reduction, \cite[Proposition~6]{23}).} Suppose each generator is an increasing real analytic bijection \(D\to U\) with positive derivative. Let \(s:D\to D\) be nonconstant and real analytic. If its graph is definable using named generators, arbitrary unary predicates and parameters, some word in generators and partial inverses is defined throughout \(D\) and equals \(s\) there. Conversely such a word defines \(s\) without extra predicates or parameters.

\textbf{Proof.} Every word has an open domain \((d,\infty)\) with \(d\ge0\), where it is analytic, increasing and unbounded. Start with the identity. Appending a generator preserves the domain. Appending an inverse restricts to the open final interval where the previous value exceeds one, nonempty by unboundedness. The inverse function theorem gives analyticity.

Apply \hyperref[res:9.1]{\mbox{Proposition~9.1}}. Choose \(\epsilon>0\) below all strictly positive left endpoints in the finite list, or take \(\epsilon=1\) if there are none. Only total words can contribute on \((0,\epsilon)\). The set \(s^{-1}(E)\) is at most countable since each of finitely many nonconstant analytic differences has isolated zeros. If no total word equals \(s\) identically, each difference from a total candidate also has at most countably many zeros. An interval cannot be covered by their union. Thus one total word agrees identically, by the analytic identity theorem on the connected domain. Conversely quantify the finitely many intermediate values using the graphs and their converses.~\(\square\)

The proof uses the left endpoint to obtain a total word. An identity of germs alone can overlook missing inputs. For example \(T_b A_b\) acts as the identity on \(U\) but this expression cannot be evaluated at \(1/2\). The theorem does not require joint analytic dependence on the base. Only the finite list used in a single formula matters.

\section{10. A group obstruction to successor}\label{a-group-obstruction-to-successor}

Two maps have the same germ at infinity if they agree above some real threshold. Increasing homeomorphisms of tails onto tails, with composition taken sufficiently far to the right, give a group of germs. The definition is independent of representatives because each map tends to infinity. A word acts from right to left.

\textbf{Analytic input (\cite[Theorem~1.1]{24}, freeness).} For distinct admissible Kneser bases every nonempty freely reduced word in the corresponding \(T_b\) and \(A_b\) represents a nonidentity germ.

This is the substantial analytic input in the negative argument. The earlier word estimates in \cite[Theorem~27]{23} imply that a candidate successor word on a tail would have at least fourteen letters. Such a bound leaves infinitely many lengths. The separation argument in \cite{24} treats arbitrary reduced words. It compares transitions near a maximal level of a word and uses quantitative separation from integer translations. Freeness is specific information about these generators. Results for translation and power groups \cite{Wh,Co} or exponential groupoids \cite{Pa} do not imply it by substituting a faster growing function.

\subsection{10.1 A fact about axes}\label{a-fact-about-axes}

For the general theory of groups acting on trees see \cite{Ser}. We give the argument for the free action needed here.

\phantomsection\label{res:10.1}\textbf{Lemma~10.1.} In a free group, a conjugate of a nonidentity element which commutes with that element is equal to it or to its inverse.

\textbf{Proof.} In the Cayley graph for a free basis a nonbacktracking loop would give a nonempty reduced identity word. Thus the graph is a tree. For a cyclically reduced nonempty word \(v\), join consecutive vertices \(v^n\) by their translated spelling paths for all \(n\in\mathbb Z\). There is no backtracking at the joins. The resulting line is translated by \(v\) through \(|v|\) edges. Conjugation transports the line and preserves this length.

Every vertex off the line has a unique nearest point on it. The path to its translate travels to the line, along it by the translation length, then out by the original distance. Its displacement exceeds the minimum by twice its distance from the line. Thus the minimizing vertices characterize the line uniquely.

A commuting element preserves that set and cannot reverse its orientation, since reflection conjugates a nonzero translation to its inverse. If it is conjugate to the original element it has equal minimum displacement. Its action on the invariant line is a translation, with nonzero length because left multiplication acts freely on vertices. The same path argument shows that this length is its minimum displacement. On the common line the two elements therefore agree or act oppositely. Their quotient or product fixes a vertex and must be the identity.~\(\square\)

\subsection{10.2 The marked translation}\label{the-marked-translation}

\phantomsection\label{res:10.2}\textbf{Theorem~10.2 (\cite[Corollary~1.2]{24}, deduction from freeness).} No word in Kneser tetrations and their inverses agrees with \(w(x)=x+1\) on a tail. Consequently no \(\mathcal N_B\) defines successor, even with arbitrary unary predicates and parameters from \(D\).

\textbf{Proof.} Suppose the germ of \(w\) belongs to the generated group. We may work in the group of all admissible generators, including two fixed bases \(b<c\) whether or not they occur in the putative word. The recurrence gives
\[
 T_b w A_b=E_b,\qquad T_c w A_c=E_c.
\]

Hence the group contains
\[
 M=(T_b w A_b)^{-1}(T_c w A_c),\qquad
 M(x)=\lambda x,\qquad\lambda=\log_b c>1.
\]

Then \(MwM^{-1}\) is translation by \(\lambda\). It commutes with \(w\). Freeness makes this an equality in the abstract free group, so \hyperref[res:10.1]{\mbox{Lemma~10.1}} forces \(\lambda=1\) or \(\lambda=-1\). Neither is possible. \hyperref[res:9.2]{\mbox{Theorem~9.2}} now excludes a definition.~\(\square\)

Using ambient generators avoids any separate growth estimate for a word supported at just one base. It is legitimate because a relation in a subgroup is still a relation in the ambient group. The tree translation length is invariant under conjugacy, while the displacement in the numerical variable changes under dilation. These two lengths play distinct roles.

\subsection{10.3 Why analyticity enters twice}\label{why-analyticity-enters-twice}

\hyperref[res:9.2]{\mbox{Theorem~9.2}} uses analyticity to promote equality on too many points to an identity. The freeness input is a further theorem about the particular analytic functions. One cannot replace it by the identity principle. For example the two increasing analytic maps \(x\mapsto x+1\) and \(x\mapsto x+2\) give a relation between a square and a generator, even though each nonidentity translation has no fixed point. Their ranges differ, but the same issue arises with common range \(U\). Take \(F(x)=x+1\) and \(G(x)=2x+1\) on \(D\). The germ of \(F^{-1}G\) is doubling. Conjugating \(F\) by doubling gives \(F^2\), a nontrivial relation between the generators. Both derivatives are positive and both maps have range \(U\).

This example separates the logical reduction, which holds for these maps, from the analytic freeness theorem. It also illustrates how a simple relation can survive every test involving only the sizes of individual orbits.

\section{11. Recovering order and a copy of arithmetic from varying bases}\label{recovering-order-and-a-copy-of-arithmetic-from-varying-bases}

We now return to \(\mathcal V_B\). The reconstruction proof in \cite{1} uses the lower endpoint \(\eta\) of the full base interval as a numerical reference. We first isolate the part of that construction in which any fixed reference above one works. In \hyperref[recovering-the-numerical-reference-without-the-base-endpoint]{Section~12} we determine its numerical scale from the same data.

\textbf{Analytic inputs from \cite[Theorems D and E]{1}.} For the normalized Kneser family the function \((b,t)\mapsto T_b(t)\) is jointly continuous on \((\eta,\infty)\times D\). The positive restrictions have positive derivatives and analytic inverses. For every fixed \(x,y>1\),
\[
 A_b(x)\longrightarrow0,\qquad
 \frac{A_b(x)}{A_b(y)}\longrightarrow
 \frac{\log x}{\log y}\qquad(b\to\infty).
 \tag{11.1}\label{eq:11.1}
\]

These follow from the large-base profile in \cite{1}, \(A_b(x)=k_b(\log x+o(1))\) at each fixed \(x>1\), with \(k_b>0\) tending to zero. Continuity of \(b\mapsto A_b(x)\) also follows from joint continuity by bracketing the inverse at two nearby heights. We use no monotonicity in the base.

The profile estimate in \cite[Theorem E]{1} has relative error \(O(1/R)\) at fixed \(x>1\), where \(R\sim\log\log b\). Taking the ratio at two fixed points therefore gives the same order of error in the second limit of \hyperref[eq:11.1]{(11.1)}. This bound decreases very slowly. It supplies neither a lower bound on the actual error nor a practical threshold for numerical matching in \hyperref[eq:11.5]{(11.5)}.

\subsection{11.1 A sufficient condition on the base set}\label{a-sufficient-condition-on-the-base-set}

Say that \(B\) is dense on a final interval if there exists \(a>\eta\) such that every open subinterval of \((a,\infty)\) meets \(B\). Points of \(B\) below \(a\) are unrestricted. In particular, \(B\) may be countable and contain no interval.

\phantomsection\label{res:11.1}\textbf{Lemma~11.1.} Under this hypothesis \(\mathcal V_B\) defines the usual order on \(D\) without parameters. It then defines the full Kneser graph for all bases above some threshold, with a freely chosen threshold parameter satisfying a definable condition.

\textbf{Proof.} The first and third projections give \(B\) and \(U\). The unique \(t\) with \(P_B(b,t,b)\) for some \(b\) is one. For any \(d\in B\) and \(z\in U\),
\[
 d<z\quad\Longleftrightarrow\quad A_d(z)\in U.
 \tag{11.2}\label{eq:11.2}
\]

The right side makes sense with no order symbol. It follows from \(A_d(d)=1\) and strict increase. Denote this test by \(C(d,z)\). Define a relation on heights by
\[
 \exists b,d\in B\
 \big(\neg C(d,T_b(x))\land C(d,T_b(y))\big).
 \tag{11.3}\label{eq:11.3}
\]

If true it gives \(T_b(x)\le d<T_b(y)\) and therefore \(x<y\). Conversely suppose \(x<y\). By \hyperref[eq:11.1]{(11.1)} and unboundedness of \(B\) one can choose \(b\in B\) with \(A_b(a)<x\). Thus \(a<T_b(x)<T_b(y)\) and density supplies \(d\) strictly between the two outputs. The threshold \(a\) occurs only in this verification.

With order available, the condition
\[
 \operatorname{Good}(d)\quad\Longleftrightarrow\quad
 d\in B\ \land\
 \forall u,v\ (d<u<v\ \Longrightarrow\
 \exists b\in B\ (u<b<v))
 \tag{11.4}\label{eq:11.4}
\]
is definable and has witnesses. Fix any such \(d\). For \(b>d\) recover \(T_b(t)=y\) by asking whether \((b,t,y)\) belongs to the closure of \(P_B\) in \(D^3\). A point belongs to that closure if every product of three open intervals containing it meets the relation. This is an order formula with six endpoints. Density and continuity put the correct graph in the closure, even with \(t\) fixed. If \(y\ne T_b(t)\) choose disjoint intervals about the two values. Joint continuity keeps nearby graph values in the interval about \(T_b(t)\), excluding the proposed point. Since \(d>\eta\), all bases considered lie in the domain of continuity.~\(\square\)

In \hyperref[eq:11.3]{(11.3)} only \(d\) must be an accessible base. Neither output has to be a base. Attempting to compare outputs by first requiring both to belong to \(B\) would leave a gap for a dense set missing many individual labels.

\subsection{11.2 Matching equal heights}\label{matching-equal-heights}

Fix \(d\) as in \hyperref[eq:11.4]{(11.4)} and work with the recovered graphs at \(b>d\) and the original graph at \(d\). Define on \(U\) the external coordinate
\[
 \phi(x)=\log_d x,\qquad L=\log d>0.
\]

Neither \(\phi\) nor the number \(L\) in the interpreted arithmetic is available yet. For \(x,y\in U\) set
\[
 x\otimes y=
 \lim_{\substack{b,c\to\infty\\ A_b(d)=A_c(y)}} T_c(A_b(x)),
 \qquad b,c>d .
 \tag{11.5}\label{eq:11.5}
\]

For clarity the graph at \(z\) says that for all \(l<z<h\) there is \(m>d\) such that every \(b,c>m\) satisfying the matching equality gives \(l<T_c(A_b(x))<h\). This is one formula in the original language once the previously defined predicates are expanded.

\phantomsection\label{res:11.2}\textbf{Lemma~11.2 (\cite{1}, with reference \(d\)).} Matching pairs exist beyond every common threshold, and \(\phi(x\otimes y)=\phi(x)\phi(y)\).

\textbf{Proof.} Given \(m>d\) fix \(b_0>m\). Choose \(c>m\) with \(0<A_c(y)<A_{b_0}(d)\). Since \(A_b(d)\to0\) and is continuous in \(b\), some \(b>b_0\) realizes the match. It is here that passing to the full graph on a final interval avoids any exact interpolation assumption on the original set \(B\).

Let \(z\) have \(\phi(z)=\phi(x)\phi(y)\). For \(1<l<z<h\),
\[
 \frac{\log l}{\log y}<\frac{\log x}{\log d}<
 \frac{\log h}{\log y}.
\]

By \hyperref[eq:11.1]{(11.1)} the analogous strict inequalities hold for \(A_c(l)/A_c(y)\), \(A_b(x)/A_b(d)\) and \(A_c(h)/A_c(y)\) whenever both bases are large enough. Equal denominators permit cancellation. Apply \(T_c\) to get the required bounds. Lower bounds at or below one hold automatically. Cofinality gives uniqueness.~\(\square\)

The unit for \(\otimes\) is the label \(d\). Define \(x\oslash y\) by solving \((x\oslash y)\otimes y=x\) in \(U\). There is still no available operation of adding \(\phi\)-coordinates.

\subsection{11.3 Addition at a regular point}\label{addition-at-a-regular-point}

Let \(F_*\) be the restriction of \(T_d\) to \(U\), with image \((d,\infty)\). Define
\[
 x\oplus y=\lim_{h\downarrow1}
 F_*^{-1}\!\left(
 (F_*(h\otimes x)\otimes F_*(h\otimes y))\oslash d
 \right)\oslash h.
 \tag{11.6}\label{eq:11.6}
\]

The label \(d\) is the multiplicative identity here. We retain the division to indicate normalization by the endpoint value of \(F_*\). Both factors have coordinate greater than one, so their product is in the domain of \(F_*^{-1}\).

\phantomsection\label{res:11.3}\textbf{Lemma~11.3.} Equation \hyperref[eq:11.6]{(11.6)} defines addition in the \(\phi\)-coordinate.

\textbf{Proof.} Put \(F=\phi\circ F_*\circ\phi^{-1}\). Its right extension satisfies \(F(0)=1\) and \(F'(0)=T_d'(1)/d>0\), by differentiating \(\log_d T_d(d^u)\). Write \(\epsilon=\phi(h)\), \(u=\phi(x)\), \(v=\phi(y)\) and \(a=F'(0)\). Then
\[
 F(\epsilon u)F(\epsilon v)=1+a\epsilon(u+v)+o(\epsilon).
\]

Since \(F^{-1}(1+w)=w/a+o(w)\) as \(w\downarrow0\), division of the inverse value by \(\epsilon\) gives the limit \(u+v\). The coordinate map is an order homeomorphism, so this numerical limit verifies the order formula.~\(\square\)

The role of a regular point can be compared directly with \hyperref[res:4.1]{\mbox{Theorem~4.1}}. If an increasing auxiliary function with endpoint value one satisfies \(F(t)=1+at^p+o(t^p)\) with \(a,p>0\), the same computation gives \((u^p+v^p)^{1/p}\). Indeed \(F^{-1}(1+w)\sim(w/a)^{1/p}\) by inversion. A positive finite derivative at zero fixes \(p=1\) in \hyperref[eq:11.6]{(11.6)}. This identifies addition \textbf{in the coordinate}. The original heights still require a separate calibration.

\section{12. Recovering the numerical reference without the base endpoint}\label{recovering-the-numerical-reference-without-the-base-endpoint}

Three steps adapt \cite{1} to the restricted-base question of \cite[Section~8]{23}. The cut \hyperref[eq:11.3]{(11.3)} compares heights even when neither output is an accessible base. Only after this comparison defines order do we take the closure needed for exact matching. The remaining step, formula \hyperref[eq:12.3]{(12.3)}, determines the numerical scale of the chosen reference without knowing the lower endpoint of the full family.

We now have a definable structure \(M=(U,<,\oplus,\otimes)\) isomorphic through \(\phi\) to positive arithmetic. In \hyperref[a-logarithm-from-the-inverse]{Sections~12.1} and \hyperref[measuring-the-missing-unit]{12.2} we write its elements in their external numerical coordinates, using ordinary arithmetic symbols for its operations. Thus \(1_M\) is represented by the label \(d\), and limits at infinity refer to the order in \(M\). In particular the occurrence of \(s+1\) in the next formula requires no successor on the original domain.

\subsection{12.1 A logarithm from the inverse}\label{a-logarithm-from-the-inverse}

The inverse \(G=F^{-1}\) is defined for \(s>1\) in \(M\). By the recurrence, with \(A=A_d\),
\[
 G(s)=\log_d A(d^s)=\frac{\log(1+A(s))}{L}.
 \tag{12.1}\label{eq:12.1}
\]

The graph supplied to \(M\) is that of \(F_*^{-1}\). The expression on the right is only for analysis. The choice of the same \(d\) for the landmark and the auxiliary tetration simplifies this identity.

\phantomsection\label{res:12.1}\textbf{Lemma~12.1 (normalized increments, cf.~\cite{1}).} In \(M\) the ordinary natural logarithm of every \(r>1\) is given by
\[
 \log r=\lim_{s\to\infty}
 \frac{G(rs)-G(s)}{s(G(s+1)-G(s))}.
 \tag{12.2}\label{eq:12.2}
\]

\textbf{Proof.} Write \(l(x)=\log_d x\) and \(p(x)=A''(x)/A'(x)\). From \(A(x)=1+A(l(x))\) for sufficiently large \(x\),
\[
 A'(x)=\frac{A'(l(x))}{Lx},\qquad
 p(x)=\frac{p(l(x))}{Lx}-\frac1x .
\]

Choose \(X\) so \(l(X)>1\), \(l(x)<x/2\) and \(1/(Lx)\le1/2\) for \(x\ge X\). Iterating down to \([l(X),X]\) bounds both functions on the tail by the compact bounds and a geometric series. Substitution gives \(A'(x),p(x)=O(1/x)\).

Uniformly for \(u\) in a compact subinterval of \(D\), \(l(ux)-l(x)=l(u)\) stays bounded while both arguments tend to infinity. Integrating \(p=(\log A')'\) over that interval gives \(A'(l(ux))/A'(l(x))\to1\). Integrating \(A'\) gives \(A(ux)-A(x)=A(l(ux))-A(l(x))\to0\). Consequently
\[
 \frac{A'(ux)}{A'(x)}\longrightarrow\frac1u,\qquad
 \frac{G'(us)}{G'(s)}
 =\frac{A'(us)}{A'(s)}\frac{1+A(s)}{1+A(us)}
 \longrightarrow\frac1u
\]
locally uniformly. Divide numerator and denominator in \hyperref[eq:12.2]{(12.2)} by \(sG'(s)\). The numerator becomes the integral of \(G'(us)/G'(s)\) from \(1\) to \(r\) and tends to \(\log r\). The denominator tends to one by the mean value theorem, since the derivative is sampled at a ratio between \(1\) and \(1+1/s\). All differences used by the formula are eventually positive.~\(\square\)

Inverting \hyperref[eq:12.2]{(12.2)} defines \(\exp\) on positive arguments in \(M\). The proof uses only two derivatives of the one fixed inverse on the relevant ray, in addition to positivity of the first.

\subsection{12.2 Measuring the missing unit}\label{measuring-the-missing-unit}

For the full interval of bases \cite{1} uses \(\eta\) as landmark. Its natural logarithm is \(1/e\), a value directly available once the coordinate exponential has been defined. For a freely chosen \(d\) the label \(d\) itself represents the number one. Reading it as the coordinate number \(d\) would be circular.

\phantomsection\label{res:12.2}\textbf{Lemma~12.2 (calibration at an arbitrary reference).} Under the preceding hypotheses the coordinate number \(L=\log d\) is definable by
\[
 L=\lim_{s\to\infty}
 \frac{\log\!\left(1/(G(\exp s)-G(s))\right)}{G(s)} .
 \tag{12.3}\label{eq:12.3}
\]

\textbf{Proof.} We use \hyperref[eq:12.1]{(12.1)} at \(s\) and \(\exp s\). The relation \(\exp s=d^{s/L}\) gives \(A(\exp s)=1+A(s/L)\) for large \(s\). \hyperref[a-logarithm-from-the-inverse]{Section~12.1} with the fixed multiplier \(1/L\) gives \(A(s/L)-A(s)=o(1)\). Hence, writing \(V=1+A(s)\to\infty\),
\[
 \begin{aligned}
 G(\exp s)-G(s)
 &=\frac1L\log\left(1+
       \frac{1+A(s/L)-A(s)}{V}\right)\\
 &\sim \frac1{LV}.
 \end{aligned}
\]

This difference is positive and eventually less than one. Its reciprocal therefore lies in the domain of the logarithm in \hyperref[eq:12.2]{(12.2)}. The numerator of \hyperref[eq:12.3]{(12.3)} equals \(\log V+\log L+o(1)\) externally and the denominator is \((\log V)/L\). This proves the formula. The external constant \(\log L\) can have either sign and never has to be represented in \(M\).~\(\square\)

In particular \hyperref[eq:12.3]{(12.3)} takes no derivative with respect to a varying base. One fixes the reference first, then takes the limit in \(s\). No uniform rate in \(d\) is required for a uniform first-order formula.

\subsection{12.3 From labels above one to all heights}\label{from-labels-above-one-to-all-heights}

Let \(L_M\) denote the label obtained in \hyperref[eq:12.3]{(12.3)}, so \(\phi(L_M)=L\). Restore the operation symbols of \(M\). For \(x\in U\) put
\[
 j_>(x)=\exp_M(L_M\otimes x).
\]

The coordinate of this label is \(\exp(L\phi(x))=x\). Its range consists of the elements strictly above \(1_M\) in \(M\). For original labels \(b,y>1\), the unique \(v>1\) satisfying
\[
 j_>(v)=\exp_M\big(j_>(y)\otimes\log_M(j_>(b))\big)
\]
is therefore \(b^y\). Denote this restricted power by \(P_>(b,y)\). The arguments of \(\log_M\) and \(\exp_M\) are in their established domains. Now for every original height \(t>0\) set
\[
 S(t)=A_d(P_>(d,T_d(t))).
\]

Both inputs of \(P_>\) exceed one. By the recurrence the right side is \(t+1\). The original successor is now available without having assumed addition on the original heights. Finally solve
\[
 j(t)\oplus 1_M=j_>(S(t)).
\]

The solution exists uniquely since the coordinate of the right side is \(t+1>1\). It satisfies \(\phi(j(t))=t\) and gives a bijection \(D\to U\). Thus \(x+y=z\) on \(D\) is expressed by \(j(x)\oplus j(y)=j(z)\), with the analogous formula for products. Powers for \(x>1\), \(y>0\) use the logarithm and exponential of \(M\) through \(j\). At \(x=1\) return one, and below one use \(x^y=1/(1/x)^y\).

\phantomsection\label{res:12.3}\textbf{Theorem~12.3 (restricted bases).} Suppose \(B\subseteq(\eta,\infty)\) is dense on a final interval. In \(\mathcal V_B\) the usual order, addition, multiplication, successor and positive binary exponentiation on \(D\) are uniformly definable without parameters.

\textbf{Proof.} \hyperref[res:11.1]{\mbox{Lemma~11.1}} defines order and the nonempty set of permitted references. \hyperref[res:11.2]{\mbox{Lemmas~11.2}}--\hyperref[res:12.2]{\mbox{12.2}} and the preceding graph constructions work for every one of them. Quantify a single \(d\) satisfying \hyperref[eq:11.4]{(11.4)} over the whole construction. The internal labels depend on \(d\), but the final graphs on \(D\) have just been identified with the same numerical operations for every choice. This proves both uniqueness and uniformity.~\(\square\)

\subsection{12.4 Tests of the hypothesis}\label{tests-of-the-hypothesis}

For \(B=(a,\infty)\) with \(a>\eta\), the infimum of the visible bases is \(a\), whose numerical logarithm is initially unknown. Equation \hyperref[eq:12.3]{(12.3)} removes the need to know it. For \(B=\mathbb Q\cap(a,\infty)\) the same proof works. The quantified relation gives order by a cut, and closure supplies exact matches even when neither matching base is rational. No definability of \(\mathbb Q\) in an ambient real field is presumed.

The proof also applies if arbitrary admissible points are added below \(a\) or points are removed while density on a final interval is retained. \hyperref[the-information-carried-by-the-base-predicate]{Section~13.4} shows that enlarging \(B\) can strictly reduce the collection of parameter-free definable relations, even within this class. In general, for \(B\subset C\) a sufficient condition to transfer definitions from \(\mathcal V_B\) to \(\mathcal V_C\) is definability of \(B\) there, since one may then use \(B(b)\land P_C(b,t,y)\). In fact definability of the whole restricted graph implies definability of \(B\) by projection. Transferring a particular operation may need less. \hyperref[res:13.4]{\mbox{Proposition~13.4}} gives the exact comparison when both base sets are dense on final intervals.

If \(B\) is finite, replace \(P_B(b,t,y)\) by the finite disjunction of \(b=d\land G_d(t,y)\) for \(d\in B\), using the elements of \(B\) as parameters. The empty disjunction is false. \hyperref[res:10.2]{\mbox{Theorem~10.2}} gives nondefinability of successor. Hence cardinality distinguishes finite sets from the countable dense example, but the argument gives no classification of infinite sets.

\section{13. Detecting integers after arithmetic recovery}\label{detecting-integers-after-arithmetic-recovery}

\subsection{13.1 A period test using addition and order}\label{a-period-test-using-addition-and-order}

Let \(H\) be a function on a right ray with
\[
 H(t)=t+P(t)+o(1)
\]
for a continuous nonconstant one-periodic \(P\). In \((\mathbb R,<,+,H)\) the set
\[
 \Gamma=\{s:\ \lim_{t\to\infty}(H(t+s)-H(t))=s\}
 \tag{13.1}\label{eq:13.1}
\]
is definable. For fixed \(s\) both arguments are eventually in the domain.

\phantomsection\label{res:13.1}\textbf{Proposition~13.1 (period group, \cite[Lemma~6.1]{5}).} One has \(\Gamma=p\mathbb Z\) for some \(p>0\) with \(1/p\) a positive integer. If multiplication is present, \(\mathbb Z\) is definable without naming \(p\).

\textbf{Proof.} A period gives the required limit. Conversely, if the limit holds, fix \(u\in\mathbb R\) and let \(t=u+n\) for integers \(n\to\infty\) in the verification. Then \(P(u+s)-P(u)=0\). As in \hyperref[oscillation-as-a-source-of-arithmetic]{Section~6} the period group is closed, nontrivial and proper, hence generated by its least positive member \(p\). Since one is a period, \(1=mp\) for a positive integer \(m\). Define \(p\) by minimality and test \(px\in\Gamma\).~\(\square\)

For positive variables alone one can restrict \hyperref[eq:13.1]{(13.1)} to \(s>0\) and compare \(H(t+s)\) to \(H(t)+s\) by arbitrarily small positive errors in both directions. This avoids negative differences. It gives \(\mathbb N_{>0}\) by the same scaling test.

There is a distinction between a fixed and a varying denominator here. For one structure with a known \(m\), the set \(m\Gamma\) is definable by repeated addition. A single formula for variable \(m\) does not follow from that observation. Multiplication and the definable point \(p\) give a uniform formula.

\subsection{13.2 Two full tetrations in an additive language}\label{two-full-tetrations-in-an-additive-language}

Use the real line now. A normalized real analytic tetration to base \(b>\eta\) in \cite{5} has domain \((-2,\infty)\), positive derivative, \(T_b(0)=1\) and \(T_b(t+1)=b^{T_b(t)}\). The equation gives \(T_b(-1)=0\) and \(T_b(t)\to-\infty\) as \(t\downarrow-2\) by taking a logarithm at \(t+1\). Iterating from zero gives unbounded positive values. Thus its range is all of \(\mathbb R\).

In \((\mathbb R,+,T_b)\) zero is the additive identity and one is \(T_b(0)\). Exchanging input and output gives the total inverse \(A_b\). Then
\[
 E_b(x)=T_b(A_b(x)+1)
\]
is the ordinary exponential everywhere. Its range is precisely \(D\), which defines order by differences. Invert \(E_b\) on \(D\) to define \(\log_b\). For \(x,y>0\),
\[
 xy=E_b(\log_b x+\log_b y).
\]

Extend by zero and signs. One full graph with addition thus gives the field. In particular no parameter naming \(b\) was needed.

\textbf{Analytic input from \cite[Theorem A]{5}.} For distinct bases \(b,c>\eta\) and such analytic tetrations, \(H=A_b\circ T_c\) has a drift \(H(t)-t\) asymptotic to a continuous one-periodic function which is nowhere real analytic. For \hyperref[res:13.1]{\mbox{Proposition~13.1}} we need only a continuous nonconstant periodic limit. The existence and regularity statement for mixed bases is a separate analytic result. The literature distinguishes existence of a phase, its regularity, and its logical use. Justus \cite{Ju1,Ju2} studied the mixed-base phase and the induced circle map. There is a domain issue behind the convergence statement. Successive applications of a real logarithm require positive inputs at every stage, even if the original argument is large. The stopped iterations in \cite{Ju3} address this issue. The historical discussion in \cite{5} credits \cite{BC} with a nowhere-analytic phase for the Kneser branches and gives an argument for general analytic tetrations. The period test uses the resulting nonconstancy and does not require differentiability of the phase.

\textbf{A second route to the periodic limit.} We give the weaker conclusion used here without invoking \cite[Theorem A]{5}. Compare the summation argument for shifted exponentials in \cite[Lemma~3.1]{11}. Put \(A=A_b\), \(S=T_c\), \(d(t)=A(S(t))-t\), \(\ell=\log_b\) and \(k=\ell(c)>0\). For \(0\le u\le1\), \(n\ge1\) and \(y=S(n+u)\), the two Abel identities give
\[
 d(n+u+1)-d(n+u)=A(ky)-A(y)
 =A(\ell(y)+\ell(k))-A(\ell(y)).
\]

The derivative estimate in \hyperref[res:12.1]{\mbox{Lemma~12.1}} applies to this \(A\) as well. Indeed \(A'(x)=A'(\ell(x))/(x\log b)\), so iteration down to a fixed compact interval first bounds \(A'\) and then gives \(A'(x)=O(1/x)\). Since \(\ell(y)=kS(n+u-1)\ge kS(n-1)\), both arguments in the last difference are at least \(kS(n-1)/2\) for large \(n\), even when \(\ell(k)<0\). The mean value theorem bounds the absolute increment by \(C/S(n-1)\) uniformly in \(u\). This bound is summable since \(S(n)\to\infty\) and \(S(n+1)=c^{S(n)}\ge2S(n)\) eventually. Thus \(d(n+u)\) converges uniformly on \([0,1]\) to a continuous function \(P\). Reindexing gives \(P(1)=P(0)\), and uniform convergence gives \(d(t)-P(t)\to0\) for its one-periodic extension.

For nonconstancy use \(\theta(x)=\exp(\exp x)\) as in \hyperref[a-simultaneous-conjugacy]{Section~8.5}. For \(a=b,c\) put \(p_a=-\log\log a\) and \(F_a=A_a\circ\theta\). The identity \(\theta(e^x-p_a)=a^{\theta(x)}\) makes \(F_a\) a real analytic Abel function with positive derivative for \(x\mapsto e^x-p_a\). Since \(F_c(x)\to\infty\) and
\[
 F_b(x)-F_c(x)=d(F_c(x)),
\]
a constant \(P\) would give a finite limit for the difference. By \cite[Theorem~8.3]{CKP} this forces \(p_b=p_c\), contrary to \(b\ne c\). This argument leaves the stronger nowhere-analytic conclusion to \cite{5}.

Earlier work of Paulsen and Cowgill \cite{PC} on incompatible growth does not by itself give a formula for the integers.

\phantomsection\label{res:13.2}\textbf{Proposition~13.2 (\cite[Theorem D and Theorem F(ii)]{5}).} For any two distinct normalized real analytic tetrations as above, the real additive group with their two full graphs defines order, multiplication and \(\mathbb Z\) without parameters. The two bases may coincide.

\textbf{Proof.} The single-graph construction above gives order and multiplication. For distinct bases, applying \hyperref[res:13.1]{\mbox{Proposition~13.1}} to the periodic limit just established therefore defines \(\mathbb Z\). If \(T,\widetilde T\) are different normalized tetrations to the same base, put \(H=T^{-1}\widetilde T\). The recurrence gives \(H(t+1)=H(t)+1\), so its drift extends periodically to the real line. A constant drift must vanish at zero and would imply equality of the two functions. \hyperref[res:13.1]{\mbox{Proposition~13.1}} applies again. This proves the two cases.~\(\square\)

One full analytic tetration by itself is compatible with o-minimality of the real field expansion \cite[Theorem F(i)]{5}. To check the normalization for \cite[Theorem~1.1 and Corollary~1.2]{CKP}, take
\[
 \tau(x)=x\log b+\log\log b,\qquad c=-\log\log b<1.
\]

Then \(\tau(b^x)=e^{\tau(x)}-c\), and \(A_b\circ\tau^{-1}\) is an analytic Abel coordinate of positive derivative for \(x\mapsto e^x-c\). The cited theorem gives o-minimality with its restriction to \([1,\infty)\), and \cite[Corollary~1.2(2)]{CKP} gives definability of the full analytic extension. To see the latter step directly, part (1) supplies the exponential. For \(E(x)=e^x-c\) we have \(E(x)>-c\) and \(E(x)\ge x+1-c\). Choose a fixed integer \(k\ge1\) with \(-c+(k-1)(1-c)\ge1\). Then \(E^k(x)>1\) on all of \(\mathbb R\), and the transformed coordinate \(F=A_b\circ\tau^{-1}\) satisfies \(F(x)=F(E^k(x))-k\). Allowing real parameters for this comparison gives \(T_b\) by inversion and the affine change. Taking a reduct preserves o-minimality. In particular the single graph plus the field cannot define the integers, even with parameters.

The obstruction to simultaneous o-minimality also follows from \cite[Corollary~8.4]{CKP}. That result concerns two analytic Abel functions for shifted exponentials whose germs belong to a common Hardy field. Their shifts must agree and their difference must be constant. In particular the conclusion holds if both are definable on tails in one o-minimal expansion of the real field. Apply the affine change above separately to the two inverse tetrations. Equality of the shifts forces equality of the bases, since \(b\mapsto-\log\log b\) is injective. The affine changes then coincide. A constant difference on a tail extends by analyticity, and both inverses vanish at one, so the constant is zero. This rules out simultaneous o-minimality for distinct normalized tetrations. \hyperref[res:13.2]{\mbox{Proposition~13.2}} goes further by giving formulas for multiplication and the integers over addition alone.

For the special base \(e\), the project \cite{OM} reports an o-minimality proof and a formalization adapting the shifted-exponential approach of \cite{CKP}. We cite this project for context. The proofs here use \cite{CKP} and the period calculation above.

\subsection{13.3 Positive integers for a dense final interval}\label{positive-integers-for-a-dense-final-interval}

\phantomsection\label{res:13.3}\textbf{Corollary~13.3.} In \hyperref[res:12.3]{\mbox{Theorem~12.3}} the positive integers are uniformly definable without parameters, using the periodic limit of \hyperref[two-full-tetrations-in-an-additive-language]{Section~13.2}.

\textbf{Proof.} Quantify two distinct original bases in \(B\). Their existence follows from density. The inverses on \(U\) and the positive tetrations give the transition for every \(t>0\). Its germ is the same as for the full tetrations. Use the positive version of \hyperref[res:13.1]{\mbox{Proposition~13.1}} and multiplication from \hyperref[res:12.3]{\mbox{Theorem~12.3}}. Every allowed pair gives the same set of positive integers, although its least positive period may depend on the pair.~\(\square\)

For the entire admissible interval this recovers the conclusion of \cite{5} using \cite{1}. For a countable dense family the argument still needs a single ternary predicate. A countably infinite vocabulary of individual graphs remains subject to \hyperref[res:10.2]{\mbox{Theorem~10.2}}.

\subsection{13.4 The information carried by the base predicate}\label{the-information-carried-by-the-base-predicate}

Write \(\mathcal R_B=(\mathbb R,+,\cdot,\mathbb Z,B)\), where the last two symbols are unary predicates. The usual order is definable in the real field by positive squares. The next statement allows arbitrary descriptive complexity for \(B\).

\phantomsection\label{res:13.4}\textbf{Proposition~13.4 (parameter-free comparison).} Suppose \(B\subseteq(\eta,\infty)\) is dense on a final interval. For each \(n\ge1\), a set \(S\subseteq D^n\) is definable without parameters in \(\mathcal V_B\) if and only if it is definable without parameters in \(\mathcal R_B\).

\textbf{Proof.} Put \(B_*=(\eta,\infty)\). The full graph \(P_{B_*}\) is itself a parameter-free definable subset of \(D^3\) in \(\mathcal V_{B_*}\). By \cite[Theorem C]{5} it is therefore definable without parameters in \((\mathbb R,+,\cdot,\mathbb Z)\). In \(\mathcal R_B\) replace every atom \(P_B(b,t,y)\) by
\[
 B(b)\land P_{B_*}(b,t,y)
\]
and restrict all quantifiers over labels to \(D\). The translation uses no named real number. The cited full-graph definition is used only in this direction, after the real field and integers have been supplied.

For the converse, \hyperref[res:12.3]{\mbox{Theorem~12.3}} and \hyperref[res:13.3]{\mbox{Corollary~13.3}} give positive arithmetic and \(\mathbb N_{>0}\) in \(\mathcal V_B\). The first projection of \(P_B\) defines \(B\). Use the difference pairs of \hyperref[three-profiles-with-the-same-lower-index]{Section~5.2}, with \((u,v)\) representing \(u-v\). In the following formulas \(B\) on a positive label abbreviates the projection. The two predicates on a pair are given by
\[
 \begin{aligned}
 u-v\in\mathbb Z
 &\ \Longleftrightarrow\
 \exists i,j\in\mathbb N_{>0}\ (u+j=v+i),\\
 u-v\in B
 &\ \Longleftrightarrow\
 \exists b\in D\ (B(b)\land u=v+b).
 \end{aligned}
\]

The first equivalence uses the fact that every integer is a difference of two positive integers. The second uses \(B\subseteq D\). Both tests are independent of the representing pair. Quantify over pairs for the real variables and substitute \((x+1,1)\) for each free positive label \(x\). This last substitution returns the required relation on the original labels.~\(\square\)

In particular, for two base sets \(B,C\) satisfying the hypothesis, \(P_B\) is parameter-free definable in \(\mathcal V_C\) exactly when \(B\) is parameter-free definable in \(\mathcal R_C\). Necessity follows by projection and sufficiency by intersecting with the full graph as above.

This comparison gives a least collection of parameter-free definable relations on positive tuples. It is attained by the full set of bases \(B_*\). Indeed, \(B_*\) is the first projection of the full graph, hence is already definable without parameters in \((\mathbb R,+,\cdot,\mathbb Z)\) by the forward argument above. Every \(\mathcal R_B\) expands that structure. Equality with the least collection holds precisely when \(B\) itself is parameter-free definable in the real field with the integer predicate. Sufficiency follows by eliminating the predicate \(B\) from formulas. Necessity follows because \(\mathcal V_B\) defines \(B\) by projection. For example, \(B=\mathbb Q\cap(2,\infty)\) gives equality, since ratios of integers with nonzero denominator define the rationals.

\textbf{Strict increase after deleting bases.} Fix \(C=B_*\) and \(a>\eta\). The sets \((a,\infty)\cup X\) with \(X\subseteq(\eta,a)\) all satisfy the density hypothesis, whereas only countably many can be defined without parameters in the fixed finite language of \(\mathcal R_C\). For any \(B\) in this family that is undefinable without parameters in \(\mathcal R_C\), the full graph is definable in \(\mathcal V_B\) by \hyperref[res:13.4]{\mbox{Proposition~13.4}} but \(P_B\) is not definable in \(\mathcal V_C\).

\phantomsection\label{res:13.5}\textbf{Corollary~13.5 (definable sets with parameters).} Under the hypotheses of \hyperref[res:13.4]{\mbox{Proposition~13.4}}, the sets definable with parameters in \(\mathcal V_B\) in every finite positive arity \(n\) are exactly the boldface projective subsets of \(D^n\) if and only if \(B\) is projective.

\textbf{Proof.} \hyperref[res:13.4]{\mbox{Proposition~13.4}}, which uses the periodic limit through \hyperref[res:13.3]{\mbox{Corollary~13.3}}, also compares definitions with parameters. Positive parameters are real parameters, and arbitrary real parameters admit positive pair representatives. The real field with the integer predicate defines with parameters exactly the projective sets \cite[Exercise 37.6]{Kec}. Thus all projective subsets of \(D^n\) are available for every \(B\) considered here.

If \(B\) is projective, all atomic relations of \(\mathcal R_B\) with real parameters are projective. The union of the finite levels of the projective hierarchy is closed under finite Boolean operations, continuous preimages and projections. Induction on formulas gives the upper bound. If \(B\) is nonprojective, the first projection of \(P_B\) violates the bound already in arity one.~\(\square\)

In particular a countable \(B\) dense on a final interval is Borel and has exactly this expressive strength with parameters. The same projective class arises in the periodic profile setting \cite[Corollary~15]{25}.

\subsection{13.5 Two distinct uses of periodicity}\label{two-distinct-uses-of-periodicity}

The periods in \hyperref[oscillation-as-a-source-of-arithmetic]{Section~6} occur in the logarithm of a scale parameter. The graph condition testing them also produces the maps \(x\mapsto x^{c^n}\). In \hyperref[eq:13.1]{(13.1)} periods occur as possible lengths of additive shifts. The condition selects a subgroup of the time line. It does not automatically supply a family acting by powers on another variable.

\textbf{Example (a transition with exactly the integer periods).} On the whole real line put
\[
 P(t)=\tfrac12\operatorname{dist}(t,\mathbb Z),\qquad H(t)=t+P(t).
\]

The distance function is \(1\)-Lipschitz. Thus \(H(y)-H(x)\ge(y-x)/2\) for \(y>x\), and bounded displacement makes \(H\) an increasing homeomorphism onto \(\mathbb R\). The drift is continuous, nonconstant and exactly one-periodic. Since its zero set is \(\mathbb Z\), every period is an integer. Formula \hyperref[eq:13.1]{(13.1)} gives \(\Gamma=\mathbb Z\) with zero asymptotic error. The same predicate is visible directly as the fixed point set of \(H\).

Conversely, in \((\mathbb R,<,+,\mathbb Z)\) take the minimum of \(|t-n|\) over integers \(n\) and solve \(z+z=\min_{n\in\mathbb Z}|t-n|\). The minimum exists by choosing the nearer of two consecutive integers bracketing \(t\). Then \(H(t)=t+z\). The two expansions of the ordered additive group are therefore interdefinable without parameters. This example concerns the hypotheses of \hyperref[res:13.1]{\mbox{Proposition~13.1}} alone. \hyperref[two-tetrations-and-their-single-transition]{Section~14.5} gives the same separation for the actual transition between two analytic tetrations.

Bès and Choffrut \cite[Introduction]{BeCh} credit Miller \cite{Mi4} and Weispfenning \cite{We} independently with the quantifier-elimination and decidability results for mixed real-integer linear arithmetic. They also study how to decide whether a relation definable with the integer predicate is already definable in ordered real addition with one. Here is a direct proof that even with parameters the common structure of our example cannot define ordinary multiplication. Represent \(x\) by \((m,u)\) with \(m\in\mathbb Z\) and \(0\le u<1\). The representation is unique. Addition of two pairs splits into two cases according as the sum of the fractional parts is below one or at least one. In each case the integer equation uses a fixed carry and the fractional equation is affine. Order is lexicographic. The integer predicate tests \(u=0\).

Thus the inverse image of each atomic relation is a finite union of products of an integer relation and a fractional relation given by linear comparisons. Function terms can first be replaced by their graphs. Finite unions of such products are closed under intersection, complementation relative to the two domains, and projection of a pair, since projection of a product is the product of the projections. The fractional relations remain semilinear by the elimination in \hyperref[res:3.1]{\mbox{Proposition~3.1}}, with the bounds on fractional variables included. This induction permits parameters. Restricting a definable graph to \((0,1)^2\) fixes both integer coordinates to zero. Its fractional part must be semilinear, which is impossible for the graph of \(x^2\) by strict convexity.

\section{14. Small differences and a change of language}\label{small-differences-and-a-change-of-language}

\subsection{14.1 What earlier examples establish}\label{what-earlier-examples-establish}

An expansion of the real order is o-minimal when every definable unary set, with parameters, is a finite union of points and intervals. Rolin, Speissegger and Wilkie \cite{RSW} showed how smooth functions on a compact interval can be decomposed into individually tame summands and noted the resulting failure of joint o-minimality. To see the integer mechanism consider
\[
 u(x)=
 \begin{cases}
 e^{-1/x^2}\sin(\pi/x),&x\ne0,\\
 0,&x=0 .
 \end{cases}
\]

Every derivative away from zero is a finite sum of an exponentially decreasing factor times powers of \(1/x\) and bounded trigonometric functions. The difference quotients at zero therefore give zero at every order. By \cite{RSW} write \(u=u_1+u_2\) on \([-1,1]\), where each \(u_i\) separately gives an o-minimal expansion of the real field. Once both summands are available in the field, their sum has nonzero zeros precisely at \(1/n\) for nonzero integers \(n\). Inversion and adjoining zero recover \(\mathbb Z\).

Rolin, Sanz and Schäfke \cite{RSS} study analytic differential equations whose separate solutions can be tame while their relative positions oscillate. The family used in \cite{8} starts from their planar equation. The additional requirements in \cite{8} concern time-one maps on a common ray, strict separation, and a single formula working for any distinct pair with only the additive group in the background.

More precisely, \cite[Theorem~1.1]{8} constructs real analytic increasing trajectories \(F_c(t)=t+O(t^{-1})\), \(F_c'(t)\to1\), \(0\le c\le1\), with time-one maps
\[
 f_c(x)=F_c(F_c^{-1}(x)+1).
\]

Each individually expands the real field o-minimally on the specified ray. For \(c<d\) the maps satisfy \(f_c>f_d\) on a common ray and their difference is \(O(e^{-\pi x})\). In particular their graphs do not cross. We explain the extraction of the integers from the asymptotic estimate, taking the construction of the trajectories and the derivative estimates in \cite{8} as inputs.

\subsection{14.2 Recovering a spacing without zeros}\label{recovering-a-spacing-without-zeros}

The following special case of Miller's extraction method \cite{Mi3} is stated in additive form in \cite[Lemma~2.1]{8}. For an unbounded set \(M\subset\mathbb R\) define its limiting differences at infinity by
\[
 \mathcal D(M)=
 \{u:\ \forall\epsilon>0\ \forall T\
 \exists x,y\in M\ (x,y>T,\ |x-y-u|<\epsilon)\}.
\]

This is a formula in the ordered additive group with \(M\) named. If on a tail \(M\) consists exactly of \(x_n=hn+\alpha+o(1)\), \(h>0\), then \(\mathcal D(M)=h\mathbb Z\). Indeed, fixed index gaps give all multiples. Conversely, approximations with errors tending to zero and both points escaping to infinity give a convergent sequence of integer multiples of \(h\) after removing errors tending to zero. Its limit is in the closed set \(h\mathbb Z\).

\phantomsection\label{res:14.1}\textbf{Lemma~14.1 (maxima test, \cite[Lemma~2.2]{8}).} Suppose a twice continuously differentiable function on a ray has the form
\[
 D_0(x)=K e^{-\pi x}(a+\sigma\cos(\pi x)+e(x)),
\]
where \(K>0\), \(1<a<\sqrt2\), \(\sigma=\pm1\) and \(e,e',e''\to0\). Then \(D_0\) is eventually positive. If \(M\) is its set of strict local maxima, \(2u\in\mathcal D(M)\) defines exactly the integers.

\textbf{Proof.} Positivity follows from \(a>1\). Divide the derivative by \(\pi K e^{-\pi x}\) to get
\[
 -a-\sigma(\cos(\pi x)+\sin(\pi x))+e'(x)/\pi-e(x).
\]

The periodic part has exactly two simple zeros per period of length two since \(a<\sqrt2\). Choose a period interval with endpoints away from these zeros. Around each zero take a small closed interval on which the derivative of the periodic part has fixed sign and magnitude bounded away from zero. On the complement its value has magnitude bounded away from zero. The error in the displayed expression tends to zero with its first derivative. Thus each translated neighborhood eventually contains exactly one crossing in the original direction and there are no others. Shrinking the neighborhoods shows that the maxima have positions \(2n+\alpha+o(1)\). Apply the limiting difference calculation.~\(\square\)

The two strict inequalities on \(a\) have different purposes. The lower one separates the graphs. The upper one leaves two derivative crossings. A small error in values with uncontrolled derivatives would not justify the count of maxima.

In \cite[Section~2.2]{8} the expansion for \(f_c-f_d\) has \(K=(d-c)(1+r)\), \(\sigma=1\), \(r=e^{-\pi}\) and \(a=(6/5)(1-r)/(1+r)\). The estimate \(r<1/11\) gives \(a>1\), and \(a<6/5<\sqrt2\). Thus the lemma applies to the absolute difference in either ordering of the two graphs. If their common domain is a ray \(J\) with finite left endpoint, the condition \(\forall x\in J\ (x+w\in J)\) defines \(w\ge0\). Consequently the formula for local maxima requires only addition and the graphs. The factor two in the test is repeated addition.

\subsection{14.3 Matching small increments}\label{matching-small-increments}

Poston \cite{Po} studies when an o-minimal expansion of the ordered additive reals defines the usual multiplication, obtaining it in particular when the expansion fails to be eventually almost linear. Miller and Starchenko \cite{MS} develop a growth dichotomy for o-minimal expansions of ordered groups. The following argument assumes a specific ratio limit and continuity, places no o-minimality restriction on the ambient structure, and gives a single formula for multiplication with the unit supplied.

A second bridge to \hyperref[recovering-order-and-a-copy-of-arithmetic-from-varying-bases]{Section~11} is the matching argument of \cite[Proposition~2.3]{8}. Let \(\varphi\) be continuous on a right ray and \(\delta_s(x)=|\varphi(x+s)-\varphi(x)|\). Suppose \(\delta_1\) is eventually positive, tends to zero or to infinity, and
\[
 \delta_s(x)/\delta_1(x)\to s\qquad(s>0).
\]

In the ordered additive group with one and \(\varphi\), define \(C(s,t,r)\) for positive inputs by the eventual implication
\[
 \exists T\ \forall x,y>T\
 \big(\delta_1(y)=\delta_s(x)\ \Longrightarrow\
       \delta_r(x)<\delta_t(y)\big),
\]
restricting to the indicated domains. Matches are cofinal. Given a large \(Y\), in the vanishing case choose \(x>Y\) with \(0<\delta_s(x)<\delta_1(Y)\), then use continuity and the limit of \(\delta_1\) beyond \(Y\). In the diverging case choose \(\delta_s(x)>\delta_1(Y)\) and argue in the opposite direction. Along matches,
\[
 \frac{\delta_t(y)}{\delta_1(x)}
 =\frac{\delta_t(y)}{\delta_1(y)}
  \frac{\delta_s(x)}{\delta_1(x)}\longrightarrow ts.
\]

Hence \(C\) holds for \(r<ts\) and fails for \(r>ts\). Its status at equality is immaterial. The supremum of the accepted \(r\) is \(ts\). This proves multiplication on positives and then on all reals by signs. The defining cut involves no division. Exactly as in \hyperref[eq:11.5]{(11.5)}, matching a denominator replaces an unavailable product of ratios.

\subsection{14.4 Which line carries multiplication?}\label{which-line-carries-multiplication}

For the trajectories of \cite{8}, \(c<d\), \(H=F_c^{-1}F_d\) satisfies \(H(t)-t=o(1)\). Indeed \(F_c^{-1}(x)=x+o(1)\) by substituting \(x=F_c(t)\), and the same estimate holds for \(F_d\). Hence \(H(t+s)-H(t)\to s\) for every fixed \(s\). The period test \hyperref[eq:13.1]{(13.1)} gives all of \(\mathbb R\). Yet \cite{8} recovers both integers and multiplication in \((\mathbb R,<,+,H)\). The maxima of the displacement supply integers. Its proof of multiplication uses the time for that displacement to halve near even integers. The matching hypothesis of \hyperref[matching-small-increments]{Section~14.3} is not inferred from the convergence of the increments of \(H\).

A different conclusion holds in \cite{30}. Let \(p\ne q\), \(E_r(x)=e^x-r\) and \(I=(c,\infty)\) invariant under both \(E_p,E_q\). Take \(A,B\) real analytic near \([c,\infty)\) with positive derivatives on \(I\) satisfying the respective Abel equations there. Name only the partial graph \(H=A\circ B^{-1}\) on \(B(I)\) over the ordered additive real group. The boundary theorem of \cite[Theorem~1.1]{30} applies even after adding restricted analytic functions on compact boxes and all predicates on powers of \(\mathbb Z\). It bounds the number of iterations of taking accumulation points required to eliminate the boundary of each unary definable set, uniformly in a definable family.

The expanded structure contains \(\mathbb Z\). Global multiplication would define \(\mathbb Q\) by integer ratios. Its boundary is all of \(\mathbb R\) and remains so under taking accumulation points, contradicting the bound. Nondefinability passes to every reduct, since a formula in the smaller language remains a formula in the larger one. Thus \((\mathbb R,<,+,H)\) cannot define global multiplication even with real parameters.

Nevertheless this reduct already defines \(\mathbb Z\). By \cite[Theorem~6.6]{5}, the drift \(H(t)-t\) is asymptotic to a continuous one-periodic function which is nowhere real analytic for \(p\ne q\), hence nonconstant. \hyperref[res:13.1]{\mbox{Proposition~13.1}} gives \(\Gamma=(1/m)\mathbb Z\) for some positive integer \(m\). For each fixed transition, the image of \(\Gamma\) under the sum of \(m\) copies of its argument is \(\mathbb Z\). This is a parameter-free formula for that structure. The argument makes no uniform choice of \(m\) across transitions. See also \cite[Proposition~5.1]{30}.

A different uniformity statement is available here. For distinct shifts and \(C^2\) Abel coordinates with positive derivatives on invariant right rays, \cite[Theorem~5.1]{11} defines the number \(1\) by a single parameter-free formula in order, addition and the transition. The formula compares the remainder after subtracting the limiting drift with the time needed to halve its absolute value. Naming \(1\) does not by itself give a formula for arbitrary integer multiples. If the indices \(m\) are bounded in advance and the drift is nonconstant, one can test the finitely many possibilities by adding the least positive period to itself until the sum equals \(1\). In the same distinct-shift setting \cite[Proposition~1.2]{11} gives a definable ordered field on a bounded interval with parameters.

The analytic hypothesis matters here. In \cite[Proposition~5.2]{30} one can keep \(B\) analytic and choose a smooth Abel coordinate \(A\) with positive derivative on a sufficiently late common ray so that the transition defines multiplication with real parameters. Thus replacing analyticity by smoothness in the general negative conclusion would be false. This example makes no assertion about every smooth choice.

\subsection{14.5 Two tetrations and their single transition}\label{two-tetrations-and-their-single-transition}

\phantomsection\label{res:14.2}\textbf{Proposition~14.2.} Let \(T,S\) be distinct normalized real analytic tetrations as in \hyperref[two-full-tetrations-in-an-additive-language]{\mbox{Section~13.2}}, with respective bases \(b,c>\eta\). The bases may coincide. Name only the graph of
\[
 H(t)=T^{-1}(S(t)),\qquad t>0 .
\]

Then \((\mathbb R,<,+,H)\) defines \(\mathbb Z\) without parameters but cannot define ordinary multiplication on \(\mathbb R\) even with real parameters. It is locally o-minimal if and only if \(b=c\). The structure \((\mathbb R,+,T,S)\) with the two full graphs defines both multiplication and the integers without parameters.

Here local o-minimality means that near each real point every definable unary set, allowing parameters, is a finite union of points and intervals.

\textbf{Proof.} \hyperref[res:13.2]{\mbox{Proposition~13.2}} gives the full-graph assertion. For the transition, write \(d(t)=H(t)-t\). If \(b\ne c\), \hyperref[two-full-tetrations-in-an-additive-language]{Section~13.2} gives a nonconstant continuous one-periodic limiting drift. If \(b=c\), the recurrence gives \(H(t+1)=H(t)+1\). The analytic extension to \((-2,\infty)\) satisfies \(H(0)=0\), so the drift extends periodically to the whole line. A constant drift would vanish, forcing \(T=S\) by analytic continuation. In either case \hyperref[res:13.1]{\mbox{Proposition~13.1}} and the fixed-\(m\) argument of \hyperref[which-line-carries-multiplication]{Section~14.4} define \(\mathbb Z\) without parameters.

\textbf{Equal bases.} Use the extension at zero only to describe the graph. Since \(H\) is increasing and fixes both endpoints of \([0,1]\), its restriction \(h\) to \([0,1)\) takes values in \([0,1)\). For \(m\in\mathbb Z_{\ge0}\) and \(0\le u<1\),
\[
 H(m+u)=m+h(u).
\]

In the coordinates of \hyperref[two-distinct-uses-of-periodicity]{Section~13.5} the graph on positive inputs therefore has two cases. For input \((m,u)\) and output \((n,v)\), require \(n=m\) and \(v=h(u)\), with either \(m>0\) or \(m=0\) and \(u>0\). This excludes the origin and involves no carry.

The function \(h\) is definable in the real field with restricted analytic functions \(\mathbb R_{\mathrm{an}}\), since the extension is analytic near \([0,1]\). For o-minimality see \cite{vdD} or take the reduct in \cite[Corollary~5.13]{DMM}. Repeat the product argument of \hyperref[two-distinct-uses-of-periodicity]{Section~13.5} with fractional relations definable in this field. The two carry cases for addition and the lexicographic order still apply. Each real parameter splits into a fixed integer and a fixed fraction. Boolean operations preserve finite unions of products, and quantifying a real variable projects away one coordinate in each factor. Thus every definable unary set is a finite union of sets
\[
 A+F=\{m+u:m\in A,\ u\in F\},
 \qquad A\subseteq\mathbb Z,\quad F\subseteq[0,1),
\]
where \(F\) is a finite union of points and intervals. Only finitely many translates meet a given bounded interval. This proves local o-minimality. Global multiplication would define \(\mathbb Q\) from \(\mathbb Z\), contradicting this description.

\textbf{Distinct bases.} Write \(T_b=T\), \(T_c=S\) and \(A_a=T_a^{-1}\) for \(a=b,c\). Consider the definable set \(\{d(n):n\in\mathbb Z,\ n>0\}\). These values converge to the limiting drift at phase zero. They are strictly monotone, since
\[
 d(n+1)-d(n)=A_b(c^{T_c(n)})-A_b(b^{T_c(n)}).
\]

Indeed \(A_b(b^{T_c(n)})=H(n)+1\) and \(T_c(n)>0\). The countable set therefore has infinitely many points in every neighborhood of its limit and contains no interval. This proves failure of local o-minimality directly, in agreement with \cite[Proposition~5.1]{30}.

To apply the boundary theorem, use the common spatial coordinate \(\theta\) and the functions \(F_a\) of \hyperref[two-full-tetrations-in-an-additive-language]{Section~13.2}. The two base-dependent affine maps there need not cancel. With \(f_{p_a}(x)=e^x-p_a\) we have \(F_a(f_{p_a}(x))=F_a(x)+1\).

Each \(F_a\) is real analytic on \(\mathbb R\) with positive derivative. Since \(\theta\) maps \(\mathbb R\) onto \(U\) and \(A_a\) maps \(U\) onto \(D\), each \(F_a\) has range \(D\). The common change of variable cancels, giving
\[
 F_b\circ F_c^{-1}
 =A_b\circ\theta\circ\theta^{-1}\circ T_c
 =H\quad\text{on }D.
\]

Choose \(x_0\) large enough that both shifted exponentials preserve \((x_0,\infty)\), and set \(t_0=F_c(x_0)>0\). The parameters \(p_b,p_c\) are distinct. Thus \cite[Theorem~1.1]{30} applies to the transition on \((t_0,\infty)\), including its expansion by all restricted analytic functions on compact boxes and all integer relations.

It remains to account for \(0<t\le t_0\). The expression \(A_b(T_c(t))\) extends analytically to a neighborhood of \([0,t_0]\), since \(T_c\) is analytic on \((-2,\infty)\) and \(A_b\) on \(\mathbb R\). Its restriction to this compact interval is therefore available in that expansion. With \(t_0\) allowed as a real parameter, joining the two pieces defines the entire positive-domain graph there. Any definition of global multiplication from that graph, even with parameters, would contradict the boundary theorem.~\(\square\)

For equal bases the periodic drift places the argument within the scope of Toffalori and Vozoris \cite[Theorem~2.7 and subsequent discussion]{TV}. They attribute the sine case to Marker and Steinhorn and explicitly discuss periodic analytic functions with a common period. Here the graph on positive times is definable from the periodic drift by addition. The product proof above makes the bounded-interval conclusion explicit.

For distinct bases the compact restriction is essential to this deduction. A negative result for a tail alone would leave open what extra information a named initial segment might supply. Here analyticity controls that segment, while the common spatial coordinate identifies the exact tail to which the theorem applies.

\textbf{An interval field in both cases.} The drift is bounded on a tail and has a nonconstant periodic limit. An affine \(H\) would therefore have slope one and constant drift, which is impossible. On some bounded open subinterval \(H''\) is nonzero. By \cite[preprint, Fact~1.1]{HW} as in \hyperref[a-field-on-an-interval-and-arithmetic-on-the-labels]{Section~4.4}, the transition structure defines with parameters an ordered field isomorphic to the real field on an interval. Its operations need not agree with the ambient ones.

In both cases a factorization of the named transition supplies neither factor as a symbol of the language. In fact, defining even one full tetration graph here would already give global multiplication by \hyperref[two-full-tetrations-in-an-additive-language]{Section~13.2}.

\clearpage
\section{15. Scope, dependencies and further problems}\label{scope-dependencies-and-further-problems}

\subsection{15.1 A comparison of languages}\label{a-comparison-of-languages}

\begingroup\small\renewcommand{\arraystretch}{1.22}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Structure
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Recovery on the specified domain
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright\bfseries\boldmath
Decisive step
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Coincidences of right divisions & Ternary heap operation & Solve for a missing point \\
Ordered positive ratio graph & Multiplication, no addition even with parameters & Linear elimination after taking logs \\
Common-domain table passing the two-scale test & A copy of positive arithmetic & The change of scale still needs identification \\
Exact periodic profiles of \hyperref[oscillation-as-a-source-of-arithmetic]{Section~6} & Addition, powers and positive integers & A variable action by discrete scales \\
Two exponential coincidence tables & Identity of nonconstant preserving maps on a tail & Simultaneous slope calibration \\
Separately named Kneser graphs on \(D\) & No successor, even with unary enrichment & Locality, analyticity and freeness \\
One ternary graph dense in bases on a final interval & Positive arithmetic, powers and positive integers & Order cuts, matching, numerical calibration and drift \\
Two distinct full analytic tetrations over addition & Field and integers & Recurrence and a nonconstant periodic drift \\
Distinct-base transition in \hyperref[which-line-carries-multiplication]{Sections~14.4}--\hyperref[two-tetrations-and-their-single-transition]{14.5} & Integers, but no global time multiplication & Period group and the boundary bound in the expansion \\
Same-base transition between distinct solutions & Integers and local o-minimality, no global multiplication & Exact periodicity and fractional coordinates \\
\end{longtable}
\endgroup

The entry for exponential coincidence tables answers a question about preserving maps. It makes no assertion of first-order definability. For the common-domain table the answer for ordinary addition ranges from uniform recovery to failure with parameters. In both cases of \hyperref[res:14.2]{\mbox{Proposition~14.2}} an interval supports a definable copy of the real field, while ordinary multiplication on the entire time line is undefinable.

\subsection{15.2 Where the proofs overlap}\label{where-the-proofs-overlap}

The algebra of \hyperref[division-coincidences-and-a-forgotten-origin]{Section~2} and the affine uniqueness arguments are included to fix the observation language. The characterization in \hyperref[ratio-tables-with-a-common-domain]{Section~4} specializes classical regular variation, while \cite{25} contains the graph formulation, the three profiles, the uniform degree obstruction and the periodic coding argument. \hyperref[which-addition-has-been-found]{Sections~5} and \hyperref[oscillation-as-a-source-of-arithmetic]{6} use these as worked examples of transporting arithmetic twice, first to a new coordinate and then back to the labels.

\hyperref[elapsed-time-and-the-freedom-of-an-abel-coordinate]{Sections~7} and \hyperref[two-exponential-clocks-determine-a-scale]{8} follow the one-way rigidity results of \cite{22}. Neither the asymptotic drift theorem of \cite{5} nor analytic dependence of the Kneser family enters that proof. Conversely, \hyperref[named-graphs-and-bounded-neighborhoods]{Section~9} uses Gaifman locality and the analytic reduction of \cite{23}, and \hyperref[a-group-obstruction-to-successor]{Section~10} uses freeness from \cite{24}. The finite length estimates of \cite{23} are historical context. They are not a premise of the freeness deduction.

The input to \hyperref[recovering-order-and-a-copy-of-arithmetic-from-varying-bases]{Sections~11} and \hyperref[recovering-the-numerical-reference-without-the-base-endpoint]{12} is the positive family and the large-base estimates of \cite{1}. The matching formula, the addition limit and the normalized logarithmic increments adapt its arithmetic proof. The additional steps of the restricted-family argument here are the cut \hyperref[eq:11.3]{(11.3)}, passage to closure after order is defined, and the scale measurement \hyperref[eq:12.3]{(12.3)}. In particular the proof does not assume the full-base definability result for a family in which that full graph is unavailable. The only additional analytic input for \hyperref[res:13.3]{\mbox{Corollary~13.3}} is the nonconstant periodic limit, obtained either from \cite[Theorem A]{5} or from \hyperref[res:12.1]{\mbox{Lemma~12.1}} and \cite[Theorem~8.3]{CKP}. \hyperref[res:13.4]{\mbox{Proposition~13.4}} uses \cite[Theorem C]{5} in the direction from the restricted graph language to the real field with two predicates. \hyperref[res:13.5]{\mbox{Corollary~13.5}} further uses the projective-set characterization in \cite{Kec}. For equal bases \hyperref[res:14.2]{\mbox{Proposition~14.2}} uses the product decomposition of \hyperref[two-distinct-uses-of-periodicity]{Section~13.5} and o-minimality of the restricted analytic field. For distinct bases it combines that same periodic limit and \cite[Theorem~1.1]{30} using the common conjugacy of \hyperref[a-simultaneous-conjugacy]{Section~8.5}.

The time-one and transition examples are comparisons with \cite{8} and \cite{30}. We have used their stated analytic estimates and boundary theorem, respectively. The constructions of the planar trajectories, the complex-analytic freeness argument, the uniform analytic estimates for Kneser functions and the general model-theoretic bounds are external results. This survey establishes the displayed deductions from them. It does not give independent proofs of those source theorems.

\subsection{15.3 What remains for restricted sets of bases?}\label{what-remains-for-restricted-sets-of-bases}

\textbf{A convergent sequence.} Suppose \(B=\{b_*\}\cup\{b_n:n\ge1\}\) with distinct admissible \(b_n\to b_*>\eta\). The order on \(B\) itself follows from \hyperref[eq:11.2]{(11.2)}. The first test is whether accessible cuts separate arbitrary heights. More precisely that particular formula works exactly when every interval \([x,y)\), \(0<x<y\), contains a point of the form \(A_b(d)\) with \(b,d\in B\).

Indeed \hyperref[eq:11.3]{(11.3)} says precisely \(x\le A_b(d)<y\). Meeting all such intervals is equivalent to meeting all open intervals by taking a smaller closed subinterval inside each. For a compact \(B\) contained in the admissible range, continuity on \(B^2\) bounds the values \(A_b(d)\) above and away from zero. Thus this test fails on both ends. It does not follow that every possible definition of order fails.

\textbf{A bounded open interval.} If its closure stays inside the admissible range, the same compactness bound applies. Even with order supplied, completion gives only a bounded interval of bases. The scale limit \hyperref[eq:11.1]{(11.1)} cannot be invoked there. Can a local comparison of nearby bases give a substitute for the limiting ratios? This would require a way to normalize the small change without assuming multiplication of the original labels.

\textbf{Sparse unbounded sets.} The cut criterion is density of the set of heights \(\{A_b(d):b,d\in B\}\). It is logically separate from the exact matching condition for \hyperref[eq:11.5]{(11.5)}. One may ask whether approximate matches, expressed using only inequalities between accessible heights, suffice when this set is dense but \(B\) itself is nowhere dense. A proof would have to check cofinality for every requested precision and show that every permitted match gives the same limiting answer.

\textbf{The order of recovery.} \hyperref[res:10.2]{\mbox{Theorem~10.2}} combines the reduction of \hyperref[named-graphs-and-bounded-neighborhoods]{Section~9} with freeness to exclude successor even in the presence of arbitrary unary predicates. \hyperref[recovering-order-and-a-copy-of-arithmetic-from-varying-bases]{Section~11} constructs order before successor. Formula \hyperref[eq:3.1]{(3.1)} constructs addition from successor and ratios. These examples leave open whether some restricted ternary family can define successor while failing to define order. A single successful definition of successor would already allow the recurrence to be read on the range of each accessible tetration. Extending that range and varying the base are further operations to justify.

The common issue in these problems is the location of the comparison. Equalities of outputs, actions on outputs, and quantification over the settings of an instrument lead to different mathematical structures. The most informative step in a reconstruction proof is often the first point at which an answer becomes a legal input to another experiment.

\section{AI assistance}\label{ai-assistance}

OpenAI ChatGPT (GPT-6.3 Astra), including the use of Codex, was used in preparing the initial exposition and worked examples. The same system was used to investigate prior work, compare overlapping arguments, rederive and check the proofs presented here, develop the restricted-base argument and revise the manuscript. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro provided AI reviews of four successive drafts and checked the formatting of subsequent drafts. Claude Opus 5.6 suggested the explicit distance-to-integers example and the projective-set consequence for restricted bases. Further suggestions by Claude included the comparison and minimality argument in \hyperref[the-information-carried-by-the-base-predicate]{Section~13.4}, both cases of \hyperref[res:14.2]{\mbox{Proposition~14.2}}, the alternative periodic-limit argument using \cite{CKP} and the interval-field observation. ChatGPT with Codex checked these arguments, revised the exposition and references, and checked the typesetting.

\clearpage
\phantomsection

\end{document}